\documentclass[12pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=16cm,textheight=23cm,centering,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={},pdftitle={Cycles of consecutive odd lengths in 2-connected graphs}]{hyperref}

\setlist{nosep,leftmargin=2.1em,topsep=3pt}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{conj}[thm]{Conjecture}
\theoremstyle{definition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\title{Cycles of consecutive odd lengths\\in $2$-connected graphs}
\author{Xingzhi Zhan\thanks{E-mail address: \texttt{zhan@math.ecnu.edu.cn}}\\[6pt]
\small Department of Mathematics, East China Normal University, Shanghai 200241, China}
\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove that for any integer $k\ge6$, every $2$-connected nonbipartite
graph of minimum degree $k$ and order at least $2k-1$ contains cycles
of $k-1$ consecutive odd lengths. Both the order bound and the
number of lengths are sharp. For each $k\in\{3,4,5\}$ we construct
counterexamples of arbitrarily large order to the consecutive-length
assertion. We prove that for these three values of $k$, every
$2$-connected nonbipartite graph of minimum degree $k$ and order
at least $2k-1$ contains cycles of $k-1$ distinct odd lengths.
Together these results strengthen a conjecture of
Faudree, Gould, Jacobson and Magnant.
\end{abstract}



\section{Introduction}

We consider finite simple graphs. For a graph $G$ with vertex set
$V(G)$ and edge set $E(G)$, let $|G|=|V(G)|$ be its \emph{order}
and $\delta(G)$ its minimum degree. The \emph{cycle spectrum} of $G$
is the set of lengths of its cycles. For a positive integer $r$,
we say that $G$ contains \emph{cycles of $r$ consecutive odd lengths}
if its cycle spectrum contains, for some positive integer $s$,
\[
               2s+1,\ 2s+3,\ \ldots,\ 2s+2r-1.
\]
The cycles may have vertices and edges in common. Consecutive even
lengths are defined analogously.

We write $d_G(v)$, or simply $d(v)$, for the degree of a vertex
$v$ in $G$. We denote the set of integers from $a$ to $b$ by $[a,b]$, the complete
graph of order $m$ by $K_m$ and the complete bipartite graph with
parts of cardinalities $p,q$ by $K_{p,q}$. We write $G-S$ for the graph
obtained by deleting a vertex set $S$, and $G-v$ for $G-\{v\}$.
The graphs $G+xy$ and $G-xy$ are obtained by adding the edge $xy$
if absent and deleting it if present, respectively. An $(x,y)$-path
is a path with ends $x$ and $y$. We specify a path or a cycle
by listing its vertices in order. Its length is the number of edges.

Ma~\cite{Ma} proved that there is an absolute constant $c$ such
that every $2$-connected nonbipartite graph of average degree at least
$cr$ contains cycles of $r$ consecutive odd lengths.
Liu and Ma~\cite[Theorem~1.3]{LM} proved that every $2$-connected
nonbipartite graph of minimum degree at least $k\ge3$ contains
cycles of $\lfloor(k-1)/2\rfloor$ consecutive odd lengths.
They conjectured that $\lceil(k-1)/2\rceil$ such lengths can be
guaranteed~\cite[Conjecture~6.1]{LM}.
Lin, Wang and Zhou~\cite[Theorem~1.1]{LWZ} proved this conjecture.
Their bound is best possible since the odd cycle lengths of $K_{k+1}$
are precisely the odd integers in $[3,k+1]$. Lin, Wang and Zhou also proved
in~\cite[Theorem~1.2]{LWZ} that for $k\ge6$ every $3$-connected
nonbipartite graph of minimum degree at least $k$, other than
$K_{k+1}$, contains cycles of $k$ consecutive integer lengths.
Li and Zhan~\cite[Theorem~3]{LZ} extended this result to $k=4,5$.

For $k\ge3$, the order condition $n\ge2k$ excludes $K_{k+1}$,
which attains the bound $\lceil(k-1)/2\rceil$ of Lin, Wang and Zhou.
In 2016, Faudree, Gould, Jacobson and
Magnant~\cite[Conjecture~1, p.~60]{FGJM} proposed the following
conjecture concerning the number of distinct cycle lengths of each
parity.

\begin{conj}[Faudree, Gould, Jacobson and Magnant]\label{fgjm}
Let $G$ be a $2$-connected graph of order $n\ge2d$ with
$\delta(G)\ge d\ge3$. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ contains cycles of at least $d-1$ distinct even lengths.
\item If $G$ is nonbipartite, then $G$ also contains cycles of at
least $d-1$ distinct odd lengths.
\end{enumerate}
\end{conj}

Faudree et al.~\cite[Theorems~4 and~5]{FGJM} proved both parts for
$d=3$. Li, Tang and Zhan~\cite[Theorem~1.1]{LTZ} proved that every
$2$-connected graph of minimum degree $k\ge3$ and order at least $2k$
contains cycles of $k-1$ consecutive even lengths. This gives a
strengthening of Conjecture~\ref{fgjm}(i). Indeed, take $k=\delta(G)$.
If $n<2k$, then $G$ is Hamiltonian by Dirac's theorem~\cite{Dirac}.
Since $|E(G)|\ge nk/2>n^2/4$, Bondy's theorem~\cite{Bondy} gives
all cycle lengths from $3$ to $n$, including $4,6,\ldots,2d$.
If $n\ge2k$, the result of \cite{LTZ} gives $k-1\ge d-1$
consecutive even lengths.

The following is our main result.\nopagebreak[4]

\begin{thm}\label{main}
For any integer $k\ge6$, every $2$-connected nonbipartite graph of
minimum degree $k$ and order at least $2k-1$ contains cycles of
$k-1$ consecutive odd lengths.
\end{thm}

\begin{rem}\label{small}
All three bounds in Theorem~\ref{main} are sharp.
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=5pt]
\item The conclusion fails for each $k\in\{3,4,5\}$ even for
graphs of arbitrarily large order. For any integer $s\ge k$,
take $s$ disjoint copies $D_i$ of
$K_{k+1}-a_i b_i$, where $a_i,b_i$ are the ends of the deleted
edge. Add two vertices $x,y$ and the edges $xa_i,yb_i$ for
$1\le i\le s$. The resulting graph $G_{k,s}$ has order $s(k+1)+2$.
Each vertex of a copy has degree $k$, and $d(x)=d(y)=s$.
Each copy contains a triangle. Deleting $x$ or $y$ leaves all
copies joined through the other vertex. Deleting a vertex of a
copy leaves that copy connected and attached to at least one of
$x,y$, which are still joined through another copy. Thus $G_{k,s}$
is $2$-connected and nonbipartite.

The cycle spectrum of $G_{k,s}$ is
\[
                         [3,k+1]\ \cup\ [8,2k+4].
\]
Indeed, $D_i-a_i$ is a $K_k$, and $D_i$ has a Hamiltonian cycle
since $a_i$ and $b_i$ can be placed nonconsecutively in a cyclic
ordering of its $k+1\ge4$ vertices. Thus the cycles within a copy
give exactly $[3,k+1]$. Since $xa_i$ and $yb_i$ are the only edges
leaving $D_i$, every cycle meeting more than one copy consists of
two $(x,y)$-paths through distinct copies. In $D_i$ an $(a_i,b_i)$-path can use any
$j$ of the other $k-1$ vertices in any order, where $1\le j\le k-1$.
The corresponding $(x,y)$-path has length $j+3$. Hence the two
path lengths range independently over $[4,k+2]$, giving exactly
$[8,2k+4]$.

The first interval contains $\lfloor k/2\rfloor\le k-2$ odd
integers. The second contains the $k-2$ odd integers from $9$
to $2k+3$. Since $7$ is missing, the longest run of consecutive
odd cycle lengths has exactly $k-2$ terms.

\item The order bound $2k-1$ is sharp. In a graph of order less
than $2k-1$, the only possible odd cycle lengths are
$3,5,\ldots,2k-3$, of which there are just $k-2$. Joining every
vertex of a $K_k$ to every vertex of an independent set of order
$k-2$ gives a $2$-connected nonbipartite graph of minimum degree
$k$ and order $2k-2$.

\item The bound $k-1$ is sharp even for graphs of arbitrarily
large order. For integers $k\ge3$ and $s\ge3$, let $G$ be the union of
$s$ copies of $K_{k+1}$ sharing an edge $xy$ and otherwise
vertex-disjoint. Then $G$ is $2$-connected and nonbipartite,
with order $s(k-1)+2$ and minimum degree $k$. For any cycle $C$
of $G$, the graph $C-\{x,y\}$ has at most two components, each
of order at most $k-1$. Hence $|C|\le2(k-1)+2=2k$, so every
odd cycle has length at most $2k-1$.

Conversely, for each $1\le i\le k-1$, take an $(x,y)$-path of
length $i$ in one copy and an $(x,y)$-path of length $i+1$ in
another. Such paths exist since $i+1\le k$, and for $i=1$ the
first path is the edge $xy$. The paths are internally disjoint
and form a $(2i+1)$-cycle. Thus $G$ has exactly $k-1$ distinct
odd cycle lengths, namely $3,5,\ldots,2k-1$.
\end{enumerate}
\end{rem}

\begin{thm}\label{distinct}
For each $k\in\{3,4,5\}$, every $2$-connected nonbipartite graph
of minimum degree $k$ and order at least $2k-1$ contains cycles
of $k-1$ distinct odd lengths.
\end{thm}

Both the order bound and the number of lengths in
Theorem~\ref{distinct} are sharp by parts~(2) and~(3) of
Remark~\ref{small}, respectively.

Theorems~\ref{main} and~\ref{distinct} together strengthen
Conjecture~\ref{fgjm}(ii). Indeed, let $G$ be a $2$-connected nonbipartite graph
of order $n\ge2d-1$ with $\delta(G)\ge d\ge3$. Put $k=\delta(G)$.
If $n\ge2k-1$, Theorem~\ref{main} or Theorem~\ref{distinct} gives
at least $k-1\ge d-1$ distinct odd cycle lengths. For $k\ge6$
we may choose $k-1$ consecutive odd lengths. If $2d-1\le n<2k-1$, the argument
preceding Theorem~\ref{main} gives all lengths from $3$ to $n$,
including $3,5,\ldots,2d-1$.

In Section~\ref{proofs} we first reduce the problem to $3$-connected
graphs by decomposing the graph along separating pairs. We then
adapt the proof of Li, Tang and Zhan~\cite{LTZ}. The main changes concern intervals
of $2k-3$ cycle lengths, the choice of parity when closing paths
through an odd cycle, and the use of an edge in a triangle to bound
the order of one part of a complete bipartite subgraph.
In Section~\ref{smallproof} we prove Theorem~\ref{distinct} by
induction on $k$. In the triangle-free case we compare the odd
cycles obtained by joining two disjoint odd cycles by two disjoint
paths.

\section{Proof of Theorem~\ref{main}}\label{proofs}
\subsection{Paths and intervals of lengths}\label{prelims}

We identify a subgraph with its vertex set when there is no
ambiguity. In particular, $G-H$ means $G-V(H)$ for a subgraph $H$
of $G$. For $S\subseteq V(G)$, let $G[S]$ be the subgraph induced
by $S$. For $v\in V(H)$, let $N_H(v)$ be the set of neighbors of
$v$ in $H$. We write $N(v)=N_G(v)$ when the graph is clear. For
$v\in V(G)$ put $N_S(v)=N_G(v)\cap S$ and $d_S(v)=|N_S(v)|$.
If $v\in V(G)\setminus V(H)$, we also write $N_H(v)$ and $d_H(v)$
for $N_{V(H)}(v)$ and $d_{V(H)}(v)$, respectively.

Two disjoint vertex sets \emph{see} each other if an edge joins
them and \emph{miss} each other otherwise. We use the same terms
for vertices and subgraphs. A set is \emph{complete to} another if
every vertex of the first is adjacent to every vertex of the second.
An \emph{attachment} of a subgraph $F$
in a set $S$ disjoint from $F$ is a vertex of $S$ with a neighbor
in $F$. Edges are \emph{independent} if they have pairwise disjoint
ends. Disjoint paths are vertex-disjoint unless otherwise specified.
A \emph{link} between two sets is a path with one end in each set
and all internal vertices outside their union. A path may be trivial,
consisting of a single vertex.

For vertices $x,y$ of a graph $H$, let $\mathcal L_H(x,y)$ be the
set of lengths of $(x,y)$-paths in $H$, with
$\mathcal L_H(x,x)=\{0\}$. When distinct vertices $x,y$ are
specified as \emph{roots}, all other vertices are called
\emph{nonroots}.

For finite sets $A,B$ of integers and an integer $c$, put
\[
 A+B=\{a+b:a\in A,\ b\in B\},\qquad
 c\pm A=\{c\pm a:a\in A\}.
\]
Let $A$ be nonempty. Its \emph{width} is $\max A-\min A$, and its
\emph{gaps} are the differences between successive terms in increasing
order. Following Li, Tang and Zhan~\cite{LTZ}, for each positive
integer $g$ we let $w_g(A)$ be the maximum width of a nonempty
subset of $A$ with gaps at most $g$. A singleton
has width zero. We say that a family of paths \emph{gives width}
$w$ with gaps at most $g$ if its set $A$ of lengths satisfies
$w_g(A)\ge w$. When the gap bound is omitted, we take $g=3$.

Translating an interval of $g$ integers by the elements of a subset
attaining $w_g(A)$ gives intervals which overlap or are adjacent
in succession. Hence for every integer $b$,
\begin{equation}\label{sum}
 A+[b,b+g-1]\ \text{contains at least }w_g(A)+g
 \text{ consecutive integers}.
\end{equation}
For nonempty $A,B$ we also have $w_g(A+B)\ge w_g(A)+w_g(B)$,
by first varying the summand in $A$ and then the one in $B$.

We write $\mathcal A_j$ for any set of $j\ge1$ terms in arithmetic
progression with common difference two. The first term may vary
from one occurrence to another.

We refer to the paper of Li, Tang and Zhan~\cite{LTZ} as LTZ.
All page and result numbers for that paper refer to version~1.
We first state three results on paths between prescribed roots.

\begin{lem}[Chiba, Ota and Yamashita~{\cite[Theorem~3]{COY}},
see also {\cite[Lemma~2.1]{LTZ}}]\label{coy}
Let $H+xy$ be $2$-connected. If at least one nonroot has degree at
least $d\ge2$ in $H$ and at most one nonroot has degree less than
$d$, then $\mathcal L_{H-xy}(x,y)$ contains an arithmetic progression
of $d-1$ terms with common difference one or two.
\end{lem}

\begin{lem}[{\cite[Lemma~2.2(i),(ii)]{LTZ}}]\label{root}
Let $xy$ be an edge of a $3$-connected graph $Q$ of order $p$,
and let $L=\mathcal L_{Q-xy}(x,y)$. Suppose that every vertex
other than $x,y$ has degree at least $d\ge3$ in $Q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Either $w_3(L)\ge2d-5$, or $p\le2d-1$, $\min L\le4$,
$\max L=p-1$ and the gaps in $L$ are at most three.
\item We have $w_3(L)\ge d-1$ unless $Q=K_{d+1}$ or
$Q-\{x,y\}=K_d$ and the neighbors of $x,y$ in this $K_d$
partition its vertex set.
\end{enumerate}
\end{lem}

In the two exceptions of Lemma~\ref{root}(ii) we call
$V(Q)\setminus\{x,y\}$ an \emph{exceptional clique} with
\emph{boundary} $\{x,y\}$. The first exception is of
\emph{complete type} and the second of \emph{partition type}.

\begin{lem}[{\cite[Lemma~2.8(ii)]{LTZ}}]\label{diff}
Let $B$ be a $2$-connected graph, let $c\in V(B)$ and let
$\emptyset\ne Z\subseteq V(B)\setminus\{c\}$.
If all vertices of degree two other than $c$ belong to $Z$, then
for some $z\in Z$ there are two $(z,c)$-paths whose lengths differ
by one or two.
\end{lem}

Suppose throughout the rest of the proof that $G$ is a counterexample
to Theorem~\ref{main}. Thus $G$ is $2$-connected and nonbipartite,
$k=\delta(G)\ge6$ and $n=|G|\ge2k-1$. We repeatedly use the following
two consequences of the assumption on odd lengths.
\begin{enumerate}[label=\textup{(\alph*)}]
\item No interval of $2k-2$ consecutive integers lies in the cycle
spectrum of $G$.
\item Any interval of $2k-3$ consecutive integers in the spectrum
starts with an even integer.
\end{enumerate}
Indeed, in (a) there would be $k-1$ odd terms, and the same would
hold in (b) if the first term were odd.

\subsection{Separating pairs}\label{cuts}
\begin{lem}\label{three}
$G$ is $3$-connected.
\end{lem}

\begin{proof}
Suppose $\{u,v\}$ is a separating pair, that is, $G-\{u,v\}$ is
disconnected. A \emph{side} consists of a
component of $G-\{u,v\}$ with its two attachment vertices $u,v$ and
all induced edges except $uv$. Both attachments meet the component
by $2$-connectivity. For each side $B$, the graph $B+uv$ is
$2$-connected, since an excursion outside $B$ can be replaced by $uv$
in any path after a vertex is deleted. Every vertex of $B$ other than
$u,v$ has degree at least $k$ in $B$.

\noindent\textbf{Paths in a side.}
A side containing an odd cycle has $(u,v)$-paths of both parities.
Indeed, link $u,v$ disjointly to that cycle in $B+uv$, allowing trivial
links. The links do not use $uv$, and the two arcs between their ends
have opposite parities.

If a side is bipartite, all its $(u,v)$-paths have the same parity.
By Lemma~\ref{coy} their lengths contain $k-1$ terms of common
difference two. There must be a path of the opposite parity outside
this side, possibly the edge $uv$. Otherwise every side is bipartite
and their bipartitions agree on $u,v$ after interchanging classes
where necessary, giving a bipartition of $G$. Closing with the
opposite-parity path gives the forbidden odd lengths.

Thus every side has both parities available. Applying Lemma~\ref{coy}
again, a progression of step two in any side can be closed to odd
cycles through another side. Consequently each side supplies an
interval
\begin{equation}\label{side}
                         [a,a+k-2],\qquad a\ge2,
\end{equation}
of $(u,v)$-path lengths. The same argument applies at every separating
pair.

\noindent\textbf{A tree of pieces.}
Start with $G$ as the only piece and call its edges \emph{real}.
Split a simple piece $P$ at a separating pair $u,v$. For each component
of $P-\{u,v\}$ form a piece consisting of the component, its edges
to $u,v$, and a new \emph{virtual} edge $uv$. Connect these pieces
in a tree by a central piece on $u,v$ with one parallel virtual edge
for each component and the old edge $uv$ if present, keeping its old
status. Pair each new edge with its mate in the central piece.
If the center would have only two edges, omit it and pair the two
new edges directly. Any previous pairing stays with the piece
containing its edge.

The new simple pieces are $2$-connected by the excursion argument
above and have smaller order. Repeating gives triangles, simple
$3$-connected pieces and pieces of parallel edges. Merge adjacent
cycle pieces by removing their paired edges and joining the two
remaining paths into a cycle. The pieces still form a tree, with
no adjacent cycle pieces.

Each tree edge represents a separation of $G$ with exactly the two
ends of its paired virtual edges in common. Each part has a vertex
outside these two ends. This follows inductively from the split,
as each new component and at least one other component are nonempty.
The real edges of the pieces partition $E(G)$. The pieces containing
a given vertex form a subtree, since a split puts each vertex outside the
separating pair in just one new piece and each of the two separating
vertices in all of them. Thus expanding
a virtual edge into the part beyond it supplies at least one whole
side and hence \eqref{side}. Different expansions in the same piece have
disjoint interiors outside that piece. A vertex incident with no
virtual edge in a piece retains its full degree there.

\noindent\textbf{Cycles in a piece.}
Call a virtual edge marked. Fix one interval \eqref{side} for each expansion.
No cycle of a piece uses three or more marks. Substituting paths for
three and fixing all other substitutions gives $3(k-2)+1\ge2k-2$
consecutive lengths. If an $r$-cycle has exactly two marks with
intervals starting at $a,b$, we obtain the $2k-3$ consecutive lengths
\[
                [a+b+r-2,a+b+r+2k-6].
\]
As the first term must be even, all cycles through these two marks
have the same parity. Moreover, their lengths cannot differ by one or two,
since the two translated intervals would then contain at least
$2k-2$ consecutive integers. These observations also apply to a
pair of parallel edges considered as a cycle.

\noindent\textbf{Simple $3$-connected pieces with at least two marks.}
Let $Q$ be such a piece. Suppose first that it has marks $vu,vt$.
Every other mark must meet $v$, because every edge of the
$2$-connected graph $Q-v$ lies on some $(u,t)$-path, by linking
$u,t$ disjointly to its ends and inserting the edge. A third mark off $v$ would
thus lie on a cycle with $vu,vt$. Set
\[
       Z=\{z\ne t: vz\text{ is marked}\}.
\]
In $Q-v$, all vertices outside $Z\cup\{t\}$ have degree at least
$k-1$. By Lemma~\ref{diff}, for some $z\in Z$ there are two
$(z,t)$-paths whose lengths differ by one or two. Adding $vz,vt$
contradicts the preceding paragraph.

The marks are therefore pairwise disjoint. By the three-edge
theorem of Lov\'asz \cite[Theorem~1.2]{DN}, any three of them
form an edge cut. Since $Q$ is $3$-edge-connected, each such cut
is minimal and consists of all edges between two parts. There
are at most three marks. Otherwise two such cuts with two common
edges would have symmetric difference a two-edge cut, impossible
in $Q$.

If there are three marks, deleting them leaves two connected
parts, since a three-edge cut is minimal here. Each part has three
distinct attachment vertices and minimum degree at least two.
Each part is $2$-connected. Indeed, a cut vertex would leave some
component with at most one edge to the other part. Removing the cut
vertex and, if needed, the far end of that edge disconnects $Q$.
In one part take two of the attachments as roots. All other vertices
except possibly the third attachment have degree at least $k$ in
that part. Lemma~\ref{coy} at degree three gives two paths differing
by one or two if the part has order at least four. If the part is a triangle, use lengths one and two. Closing by the two marks and a fixed path
in the other part is again impossible.

Now let the only marks be $e=uv$ and $f=st$. Since all cycles
through them have the same parity, applying the signed graph theorem
of DeVos and Nurse \cite[Theorem~1.1]{DN} to $Q$ with sign $-1$ on
every edge shows that $Q-e-f$ is bipartite.
Suppose $|Q|\ge5$. In $(Q-t)-e$, with roots $u,v$, joining the
roots gives the $2$-connected graph $Q-t$. Every nonroot except possibly $s$ has degree at least $k-1$,
and at least one nonroot different from $s$ exists. Lemma~\ref{coy} gives $k-2$ lengths of step two by
bipartiteness. Closing with the expansion of $e$ yields
\[
                  2(k-3)+(k-1)=3k-7\ge2k-2
\]
consecutive lengths. Thus the only possible internal simple
$3$-connected piece is $K_4$ with two opposite marks.

\noindent\textbf{Leaves and cycle pieces.}
A parallel piece has at most one real edge by simplicity of $G$,
so it has at least two marks. No two real edges in a cycle piece are
consecutive, since their common vertex would have degree two in $G$.
Thus a cycle piece has exactly two marks and one or two real edges.
Every leaf of the tree is consequently a simple $3$-connected
piece $Q$ with one mark $uv$. All vertices other than $u,v$ have
degree at least $k$ in $Q$.

The $(u,v)$-path lengths in $Q-uv$ cannot contain a set of width
at least $k-1$ with successive gaps at most three. Indeed, adding
the opposite interval \eqref{side} would fill an interval of at least
$2k-2$ integers. Successive translates of \eqref{side} overlap or touch. By Lemma~\ref{root}(ii)
there are only two possibilities.
\begin{itemize}
\item $Q=K_{k+1}$. The lengths in $Q-uv$ are $[2,k]$.
\item $Q-\{u,v\}=K_k$, and the neighbors of $u,v$ in this clique
partition it into two sets of size at least two. The lengths in
$Q-uv$ are $[3,k+1]$, by choosing the first and last clique
vertices in different sets.
\end{itemize}
Both graphs $Q-uv$ have cycles of all lengths in $[3,k+1]$.
In the first case use a $K_k$ and insert the remaining vertex on
an edge avoiding its nonneighbor. In the second insert one terminal
between two of its neighbors placed consecutively on a Hamiltonian
cycle of the clique. In particular, $3,5,7$ occur since $k\ge6$.

Suppress the cycle pieces in the tree only, retaining their real edges
in the expansions of the original marks. A leaf seen across such a piece must be of the
first type. Indeed, at least one terminal of its mark is incident
with a real edge in the cycle piece. This terminal occurs only in
the leaf and the cycle piece, since neither has another mark there.
It needs at least $k-1$ neighbors inside the leaf, whereas the
second type gives at most $k-2$. Thus each branch ending directly
in a leaf of the reduced tree gives \eqref{side} with $2\le a\le4$.
A cycle piece adds at most two edges to a path starting at length two.

\noindent\textbf{Finishing the separation argument.}
The sum of two such leaf intervals starts between $4$ and $8$
and ends at or above $2k$.
The odd terms of the sum, together with $3,5,7$, give all odd
lengths from $3$ to $2k-1$. This settles the case where the reduced
tree consists of two leaves. If a cycle piece intervenes, count its
one or two real edges just once, adding them to the interval of
one leaf only.

Otherwise root the reduced tree at a leaf and take an internal
piece farthest from the root. Its children are leaves. For a
parallel piece with no real edge use two children as above.
Write $[b,b+k-2]$ for the interval contributed by the parent mark
and $[a,a+k-2]$ for that of a child. If the parallel piece has a
real edge, closing the parent paths either with this edge or through
the child gives
\[
       [b+1,b+k-1]\ \cup\ [a+b,a+b+2k-4].
\]
For $K_4$ with opposite marks, the ends of the parent mark can
be joined in two steps or through the child in $[a+2,a+k]$
steps. Closing the parent paths gives
\[
       [b+2,b+k]\ \cup\ [a+b+2,a+b+2k-2].
\]
Since $2\le a\le4\le k-1$, the two intervals in each union overlap
or are adjacent. Their unions contain $a+2k-4$ and $a+2k-3$
integers, respectively, contradicting (a).
\end{proof}
\subsection{Subgraphs with many path lengths}\label{cores}

If $n=2k-1$, the argument preceding Theorem~\ref{main} shows that
$G$ is pancyclic. In particular, $G$ contains cycles of all $k-1$
odd lengths $3,5,\ldots,2k-1$, a contradiction. Thus $n\ge2k$.

We adapt the core argument of Li, Tang and Zhan~\cite[pp.~39--43]{LTZ}
to odd cycle lengths. We specify which local path constructions
we use and give separate arguments for the steps that depend on
the parity of the cycles.

For positive integers $a,b$ put
\[
             h(a,b)=\max\{3,a+b-\mathbf 1_{a=b}\},
\]
where $\mathbf 1_P$ is one if $P$ holds and zero otherwise. We call a
graph $Q$ of order $m\ge4$ a \emph{core} if the following conditions
hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Q$ has cycles of every length in $[3,m]$, and if $m=5$ it
contains the wheel $W_5$ with four rim vertices.
\item For nonempty $A,B\subseteq V(Q)$ of orders $a,b$ with
$|A\cup B|\ge2$, there is a path from $A$ to $B$ of each positive
length in $[m-h(a,b),m-1]$, except possibly length two when
$m=7$ and $\{a,b\}=\{1,4\}$. Internal vertices may belong to $A\cup B$.
\end{enumerate}
Thus we add a triangle to the cycle requirements in the definition
of a core in LTZ. Write $D_3^-$ for the graph obtained from $K_{4,3}$
by adding two disjoint edges in the part of order four and deleting
one edge between the parts. The \emph{triangular prism} consists of
two disjoint triangles joined by a perfect matching between them.

\begin{lem}\label{nocore}
$G$ contains no core. In particular, it contains none of $K_4$,
$W_5$, the triangular prism and $D_3^-$.
\end{lem}
\begin{proof}
Suppose $S_0$ is a core of maximum order $m$. We have $m\le2k-2$,
since otherwise $3,5,\ldots,2k-1$ occur. Also $n\ge3k-1$. Indeed,
if $n\le3k-2$, then $\delta(G)\ge(n+2)/3$. As $G$ contains a
triangle, the theorem of Brandt, Faudree and Goddard~\cite{BFG}
gives every length from $3$ to the circumference. By Dirac's
theorem~\cite{Dirac} the circumference is at least
$\min\{n,2k\}\ge2k-1$, so $G$ contains cycles of lengths
$3,5,\ldots,2k-1$, a contradiction.

\noindent\textbf{Enlarging the vertex set.}
Let $Z$ consist of the vertices outside $S_0$ with more than $m/2$
neighbors in $S_0$, and put $S=V(S_0)\cup Z$. We use the following
facts from the insertion argument in the proof of
\cite[Lemma~2.44, pp.~39--41]{LTZ}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $Z\ne\emptyset$, then $m=2t-1$ and $S=U\cup T$, where
$U$ is the common neighborhood in $S_0$ of the vertices of $Z$,
$|U|=t$, and $T=S\setminus U$ is independent. The set $U$ together
with any $t-1$ members of $T$ contains a copy of $S_0$.
\item Each vertex outside $S$ has at most $\lfloor m/2\rfloor$
neighbors in $S$. For $a,b\le\lfloor m/2\rfloor$, the path condition
of $S_0$ holds in $G[S]$ with the same $m$.
\end{enumerate}
These facts apply here because the enlargements in that argument
insert one or two vertices and retain the original triangle.
When vertices of the independent set are exchanged, the resulting
copy of $S_0$ also contains a triangle. The checks of short paths in
that argument use only Hamiltonian-connectedness and the indicated
neighborhoods. The exception for $m=7$ cannot arise in (ii).

For every component $F$ of $G-S$ of order $p$ we have
$\delta(F)\ge k-\lfloor m/2\rfloor\ge1$ by (ii).
Let $P$ be a path of length $\ell$ in $F$, and let $A,B$ be the
neighborhoods in $S$ of its two ends, respectively. Suppose that
$a=|A|\ge1$, $b=|B|\ge1$ and $|A\cup B|\ge2$. For each
$r\in[m-h(a,b),m-1]$, condition (ii) gives a path in $G[S]$ of
length $r$ with distinct ends $u_r\in A$ and $v_r\in B$. These
ends may depend on $r$. Together with $P$ and the two corresponding
attachment edges, this path gives a cycle of length $\ell+2+r$.
Thus $G$ has cycles of all lengths in
\begin{equation}\label{join}
                    [m+2+\ell-h(a,b),m+1+\ell].
\end{equation}
Here $\ell=0$ is allowed if the vertex has at least two neighbors in $S$.
Let $h_0$ be a positive integer such that $h(a,b)\ge h_0$ for
every path under consideration. Taking the last $h_0$ terms
of~\eqref{join} and applying~\eqref{sum}, we see that it suffices
to find path lengths of width $2k-2-h_0$
with gaps at most $h_0$. This criterion is the same for the two
parities. We treat explicitly the two steps in the component
argument of LTZ where the interval has only $2k-3$ terms.

\noindent\textbf{End blocks.}
Suppose $F$ has a cut vertex. An \emph{end block} of $F$ is a block
$B$ containing just one cut vertex $c$ of $F$. We call $B-c$ its
\emph{interior}. Choose two end blocks with cut vertices
$c,c'$ and let $f,g$ be the respective maximum values of $d_S$ in
their interiors. Both are positive by $3$-connectivity. Put $d_1=k-f$.
The paths from vertices attaining $f$ to $c$ give width $d_1-1$
with gaps at most two. For a $2$-connected block, add a root adjacent
to all maximizers, join it to $c$ and apply Lemma~\ref{coy} at degree
$d_1+1$, deleting the first edge of each path. A cut-edge gives the
same assertion since then $d_1=1$. The analogous bound holds at $c'$.
If $f\ne g$, joining the two blocks by a fixed path and using
\eqref{join} gives at least
\[
                 (k-f-1)+(k-g-1)+f+g=2k-2
\]
consecutive lengths. Thus all end blocks have the same maximum $f$.

We recall the end-block reduction of~\cite[p.~41]{LTZ}.
If $f=1$, Lemma~2.9 there gives width $d_1-1$ with gaps at most
three from a fixed vertex seeing $S$, allowing the replacement
specified in that lemma. Every possible replacement has degree
$d_1$ in the block and so sees $S$. At the other end choose a
vertex seeing a different attachment, possible by $3$-connectivity.
Lemma~\ref{coy} there gives width $d_1-2$, enough with $h_0=3$.
If $f\ge2$, width $d_1$ with gaps at most three from vertices with
$d_S\ge f-1$ suffices in either block, since
$d_1+(d_1-1)+(2f-1)=2k-2$.
For $d_1=1$ a $2$-connected block gives this by Lemma~\ref{diff}.
Suppose $d_1\ge2$ and put $d=d_1+1$. Then each end block $B$
is $2$-connected. Let $c$ be its cut vertex and adjoin a root
$z$ adjacent precisely to $c$ and the maximizers of $d_S$ in
$B-c$. Each maximizer has degree at
least $d_1$ in $B$ and gains one neighbor. Every other vertex of
$B-c$ already has degree at least $d$ in $B$. Apply
Lemma~\ref{root}(ii) at degree $d$ with roots $z,c$, first reducing
to a $3$-connected graph if necessary as in~\cite[Lemma~2.5]{LTZ}.
Unless an exception occurs, extend the paths back to $z,c$ as in
that reduction and delete the first edge at $z$. Both operations
preserve the width $d-1=d_1$.

Suppose the reduction gives an exceptional clique $K$ in a proper
side with boundary $u,v$. The clique avoids $z,c$ by construction.
Neither boundary vertex is $z$, since deleting $z$ and any vertex
of $B$ leaves a connected graph. Thus the vertices of $K$ have
degree exactly $d$ in $B$ and are not maximizers. Hence for
each $v'\in K$ we have $f-1=k-d\le d_S(v')<f$, so $d_S(v')=f-1$.

Choose a shortest path in $B$ from $\{u,v\}$ to $c$, starting at
$u$, say. It avoids $K$ and $v$ and may be trivial. In the complete
type, $|K|=d-1$, and paths starting in $K$ and ending at $u$ have
all lengths in $[1,d-1]$. Inserting $v$ between two consecutive
clique vertices on a path of length $d-1$ gives length $d$.
In the partition type, $|K|=d$. For each $1\le i\le d$, take
$i$ distinct vertices of $K$, the last one adjacent to $u$, and
append $u$. In either case, appending the fixed path from $u$ to
$c$ gives width $d-1=d_1$ in $B$. The starting vertex may vary,
since~\eqref{join} supplies the last $2f-1$ terms for every such
choice paired with a maximizer in the other end block.

If the whole augmented block is of the partition type, every
clique vertex has degree at most $d$ in $B$ and hence has
$d_S\ge f-1$. The same construction with $c$ in place of $u$
gives $[1,d]$. Only the complete type remains. Thus $B-c$ is a
$K_{d_1}$ complete to $c$, and every vertex of $B-c$ sees $z$
and hence attains $f$. The same description of $B-c$ holds for
a cut-edge when $d_1=1$.

For a path of length $j$ between the two cut vertices, possibly
$j=0$, we may add $[1,d_1]$ at either end. Formula~\eqref{join}
now gives
\begin{equation}\label{firstshort}
                 [m+5-2f+j,m+1+2d_1+j].
\end{equation}
Its $2k-3$ terms must start even, so $j\equiv m+1\pmod2$.
One end interior alone extends $[3,m]$ through $m+d_1$ by
\eqref{join}. Since $m\ge2f$, the upper end of~\eqref{firstshort}
is at least $2k+1$. The intervals must be separated, whence
$j\ge d_1+2f-3\ge3$.

Every intervening $2$-connected block is bipartite, for otherwise
the two parities of paths between its cut vertices would give
different parities of $j$. In such a block apply Lemma~\ref{diff}
toward one cut vertex from the other cut vertices and all noncut
vertices of degree two. A difference of two from a cut vertex
extends~\eqref{firstshort} by two. From a noncut vertex of degree
two we have $d_S\ge k-2$ and obtain at least
$2+(d_1-1)+(k-2)+f-1=2k-2$ consecutive lengths by extending at
the other end to an end interior. Thus removing the end interiors
leaves a tree. On a diameter of this tree, of length $j$, the
second vertex has degree two in $F$. Otherwise two end cut vertices
would be at distance at most two. Starting there and ending in the
opposite end interior gives path lengths $[j,j+d_1-1]$ with
$h(a,b)\ge2f-1$ for the two endpoint neighborhood sizes $a,b$.
Their closing interval starts at $m+3-2f+j$ and
overlaps~\eqref{firstshort}, again a contradiction.

\noindent\textbf{The order of a component.}
We show that $m+p<2k$. Suppose otherwise. If $p\le3$, then $F$ is
complete since it has no cut vertex, and $d_S\ge k-p+1$ on $F$.
Using lengths $0$ through $p-1$ in~\eqref{join} extends $[3,m]$
through $m+p$. Let $p\ge4$. Then $F$ is $2$-connected. Let $f\ge g$
be the two largest values of $d_S$ on distinct vertices of $F$.
There are three independent edges from $F$ to $S$ by
$3$-connectivity. Put
\[
 a=\max\{1,g-\mathbf 1_{f=g}\},\qquad
 R=\{v\in F:d_S(v)\ge a\}.
\]
Call an inclusion-minimal component of $F$ minus a separating pair,
over all such pairs, an \emph{end}. Its two boundary vertices are
its exits.

Suppose that an end $U'$ with exits $s,t$ satisfies $U'\cap R=\emptyset$.
Set
$b=\max_{v\in U'}d_S(v)$ and $d_2=k-b$. Then $1\le b\le f-2$
by $3$-connectivity and the choice of $a$. The graph on $U'$ and
its exits with $st$ added is $3$-connected by minimality.
For $f\ge k-2$ link vertices attaining $f,g$ disjointly to the exits
outside $U'$. Since $2k-2-h(f,g)\le d_2-1$, with strict inequality
for $f=k-1$, Lemma~\ref{root}(ii) and the widths $d_2-2$ in its
two exceptions leave only $f=k-2$, $m\ge2k-4$, $d_2\ge4$ and
an exceptional clique with $d_S=b$ throughout.

Approach either exit from a fixed vertex attaining $f$, with the
other exit and $U'$ avoided before arrival. For each such approach
of length $j$ we can continue for $[1,d_2]$ steps into the clique,
using the other exit if necessary. Thus~\eqref{join} gives
\begin{equation}\label{secondshort}
                  [m+3+j-f-b,m+1+j+d_2].
\end{equation}
There are $2k-3$ terms. The first is even, so
$j\equiv m+1+f+b\pmod2$. Also $j\ge2$, since otherwise this
interval joins $[3,m]$ and reaches at least $2k-1$.
In the component of the fixed vertex in $F-\{s,t\}$ restore the
two exits as a single vertex $r$. The resulting graph has at
least three vertices by the lower bound on $j$. Deleting $r$
leaves the original component connected. After any other vertex
is deleted every remaining component off $r$ still sees an exit
by $2$-connectivity of $F$. Thus this graph is $2$-connected. It is bipartite, since an odd cycle would give approaches of
both parities. Apply Lemma~\ref{diff} toward $r$ from the fixed
vertex and the other vertices of degree two. At such a vertex at
most one neighbor was lost by identification, so $d_S\ge k-3>b$.
The difference of two now gives at least
$(d_2-1)+2+(f+b-1)=2k-2$ consecutive lengths.

For $f\le k-3$ we use the two-end path calculation
of~\cite[p.~42, proof of Lemma~2.44]{LTZ}. We detail its bounds to
make clear how the paths are closed. Take an end in a different
component of $F-\{s,t\}$. Denote this end by $U_1$ and put $U_2=U'$.
Let $c=\max_{v\in U_1}d_S(v)$ and $d_1=k-c$. Thus
$d_i=k-\max_{v\in U_i}d_S(v)$ for $i=1,2$.

Suppose $b=c$. Since $F$ is $2$-connected, it has a cycle $C$
through a chosen vertex of each end. The ends lie in different
components of $F-\{s,t\}$, so neither contains an exit of the other.
As each end can be entered or left only through its two exits,
$C$ traverses each end in a single path between its exits.
This holds even if the two pairs of exits coincide.

Take a shortest path from a vertex attaining $f$ to $C$, allowing
a trivial path. It avoids both ends, since $f>b=c$ and all the
exits lie on $C$. From the point of arrival follow $C$ in one
direction, traversing the first end and stopping at the entrance
to the second. Finish in the second end at a vertex attaining $b$,
avoiding its other exit.

For the first traversal apply Lemma~\ref{coy} with the two exits
as roots to the graph induced by the end and its exits, with the
edge between the exits deleted if present. Adding this edge gives
a $3$-connected graph by minimality of the end. The nonroots have
degree at least $d_2$, so the lengths have width at least $d_2-2$
with gaps at most two. For the second end, deleting the unused
exit from the analogous $3$-connected graph leaves a $2$-connected
graph. Add a root adjacent to all maximizers in the end and take
the remaining exit as the other root. Joining the roots gives
$2$-connectivity. Each maximizer regains any degree lost by the
deletion, and each other nonroot had degree at least $d_2+1$
before the deletion. Lemma~\ref{coy} at degree $d_2$ therefore
gives the same width after the edge at the new root is removed
from each path. The two path choices are independent since the end interiors
are disjoint and the path in the second end avoids its unused exit.
Since $f\ge b+2$, \eqref{join} gives at least
\[
                 2(d_2-2)+f+b\ge2k-2
\]
consecutive cycle lengths, a contradiction.

Thus $b\ne c$. For either end, the paths from vertices attaining
its maximum to a prescribed exit have width at least $d_i-1$
with gaps at most two, or $d_i-2$ if the other exit is avoided.
Indeed, adjoin a root adjacent to the maximizers as above and use
Lemma~\ref{coy} at degree $d_i+1$, allowing the other exit to be
the exceptional nonroot, or at degree $d_i$ after deleting that
exit. If the exit pairs differ, take a shortest path between
them, using the trivial path at their common exit if they meet.
This path avoids both end interiors and the two unused exits.
Thus we may use the full width in each end, and~\eqref{join}
gives $(d_1-1)+(d_2-1)+b+c=2k-2$ consecutive lengths.

Now suppose both ends have exits $s,t$. For $\{i,j\}=\{1,2\}$,
adjoin to $U_i$ a root $z_i$ adjacent to all its maximizers and
to no other vertex. Counting $s,t$ as well, each vertex of $U_i$
has degree at least $d_i+1\ge4$. Every end block of the augmented
graph whose interior avoids $z_i$ has an interior vertex seeing
$s$ or $t$. Otherwise its cut vertex would separate that interior
from $s,t$ in $F$, contrary to $2$-connectivity. If the augmented
graph is a single block, its interior relative to $z_i$ is $U_i$
itself and sees both exits. Hence we may apply
\cite[Lemma~2.11]{LTZ} with degree parameter $d_i$.

Delete the initial edge at $z_i$ from the paths in that lemma.
In the first alternative we obtain width $d_i-1$ to one exit
without using the other, so we may use the full width $d_j-1$
to the same exit in $U_j$. In the second alternative we obtain
$2d_i-1$ consecutive lengths to either exit, possibly using the
other. Avoiding that other exit in $U_j$ gives total width at least
$(2d_i-2)+(d_j-2)\ge d_i+d_j-2$. In both cases the gaps are at
most three and $h(b,c)=b+c\ge3$. Thus~\eqref{join} gives at least
$d_i+d_j-2+b+c=2k-2$ consecutive lengths.

Only the third alternative remains for both ends. Each $U_i$
induces a $K_{d_i-1}$ whose vertices are adjacent to $s,t$ and
$z_i$. Paths through one exit give $[2,d_1+d_2-2]$ and inserting
the other exit adds $d_1+d_2-1$.
Formula~\eqref{join} joins these lengths to $[3,m]$ and reaches
$m+d_1+d_2\ge2k$. Thus every end contains a vertex of $R$.

We finish the component argument with the auxiliary graph of
\cite[pp.~42--43]{LTZ}. For $f>g$ take the unique maximizer and
the rest of $R$ as two sets. For $f=g=1$ split the neighbors in
$S$ into two nonempty classes and group $R$ accordingly. For
$f=g\ge2$ take the set of maximizers and $R$, using two singletons
instead if $|R|=2$. Represent each singleton by itself and each
larger set by a new root adjacent to that set. Join the two roots
$x,y$, obtaining $Q$. Each new root has at least two neighbors
in $F$. A pair separating $F$ leaves every component meeting $R$,
so each such component contains or sees a surviving root. This
proves $3$-connectivity of $Q$. Nonroots have degree at least
$d=k-a+1\ge3$.

Let $j$ be the number of new roots. Deleting them from each
$(x,y)$-path in $Q-xy$ permits
\eqref{join} with $h_0=h(f,g)$. Since $2d-5+h_0\ge2k-2$,
Lemma~\ref{root}(i) leaves $|Q|\le2d-1$, a minimum path length
$\ell\le4$, a Hamiltonian path and gaps at most three. We obtain
\[
                     [m+2+\ell-j-h_0,m+p].
\]
This joins $[3,m+\mathbf 1_{f\ge2}]$ unless $\ell=4$ and
$j+h_0+\mathbf 1_{f\ge2}\le4$. The three independent edges then
force $f=g=1$ with one old root $x$. Choose $z\in N_{Q-xy}(y)$,
which is possible since $y$ has at least two neighbors in $F$.
Since $\ell=4$, $z$ is adjacent neither to $x$ nor to any neighbor
of $x$ in $Q-xy$. As $d_{Q-xy}(x)\ge k-1$ and $|Q|\le2k-1$, we
obtain
\[
                d_Q(z)\le |Q|-2-(k-1)\le k-2<d,
\]
a contradiction.

\noindent\textbf{Using two components.}
Write $d_0=k-\lfloor m/2\rfloor$ and $\epsilon=m\bmod 2$.
We have proved
\[
                    d_0+1\le p\le2d_0-1-\epsilon.
\]
In particular, if there is a component then $d_0\ge2$ and $p\ge3$.
There are at least two components when $S=V(S_0)$ by the order
bound. Otherwise $m=2t-1$ with $t<k$. If there were at most one
component, then $|G-S|\le2(k-t)$. Counting edges from $T$ to
$G-S$ gives $|T|(k-t)\le(t-1)|G-S|$, whence
$n\le2k+t-2<3k-1$.

In each $F$ any two vertices admit paths of lengths $2$ and $p-1$
by the degree bound and Hamiltonian-connectedness
\cite[Lemma~2.12]{LTZ}. The gaps between the available lengths are
at most three. For $d_0=2$ this is immediate. For $d_0\ge3$ deleting
two vertices leaves too few vertices for two components of order at
least $d_0-1$. Thus Lemma~\ref{root}(i) applies after joining the
two prescribed vertices, and $2d_0-5\ge p-4$ suffices since the
two extreme lengths are available. Using independent edges to $S$
in~\eqref{join} gives all lengths from $3$ through $m+p$.

Take two components $F_1,F_2$. If $Z\ne\emptyset$, let $F_2$
see a vertex $x\in Z$, possible since $d_S(x)=t<k$. Put
$p_0=\max\{|F_1|,|F_2|\}$. We recall the construction of two
disjoint paths in $S$ from~\cite[p.~43]{LTZ}. Choose two
independent edges from each $F_i$ to $S$, and let $d_i$ be the
larger of the degrees in $F_i$ of their ends there. We can choose
these edges so that the two paths pair the attachments of $F_1$
with those of $F_2$, with total length $\lambda$ satisfying
\begin{equation}\label{lambda}
                    2k-4-d_1-d_2\le\lambda\le m-2+\epsilon .
\end{equation}
Coincident attachments may be paired by a trivial path.

To see this, take a Hamiltonian path between the two attachments
of $F_1$ in a copy of $S_0$. Removing the edges and internal
vertices of a segment of length $j\ge1$ between the attachments of
$F_2$ gives $\lambda=m-1-j$. Thus it suffices that
$j\le m+3-2k+d_1+d_2$, whose right side is at least $3+\epsilon$
since $d_i\ge d_0$.

Suppose first that $S=V(S_0)$. After choosing two independent
edges from each $F_i$ to $S$, label the components so that
$d_1\ge d_2$. Keep the two edges from $F_1$ fixed and let $u,v$
be the chosen ends in $F_2$. On a Hamiltonian path in $S_0$ between
the two attachments of $F_1$, mark $N_S(u)$ and $N_S(v)$. Choose
a shortest segment with distinct ends, one in each neighborhood,
and use the edges from $u,v$ to the respective ends as the new
joining edges. This leaves $d_2$ unchanged. Let $j$ be the length
of this segment.

If $j=1$, the required bound is immediate. For $j\ge2$, put
$s=d_S(u)+d_S(v)$ and $c=|N_S(u)\cap N_S(v)|$. Since all neighbors
of $u,v$ outside $F_2$ lie in $S$, we have
\[
 s\ge 2k-d_{F_2}(u)-d_{F_2}(v)\ge 2k-2d_2\ge 2k-d_1-d_2.
\]
There are $s-c$ marked positions. The chosen segment is a gap
between successive marked positions by minimality. Every gap
incident with a common mark has length at least $j$, so at least
$\max\{1,c-1\}$ gaps have length at least $j$. Hence
\[
 m\ge s-c+\max\{1,c-1\}(j-1)\ge s+j-3,
\]
which gives $j\le m+3-2k+d_1+d_2$ as required.

Now suppose that $Z\ne\emptyset$. Fix an edge from $x\in Z$ to
$F_2$ as above. Of three independent edges from $F_2$ to $S$, at
most two meet this edge. Choose one disjoint from it and denote
its end in $S$ by $y$. Of three independent edges from $F_1$ to
$S$, at least two avoid $x$. Choose two such edges and denote
their ends in $S$ by $u,v$.
For $t\ge4$ a copy of $S_0$ avoiding $x$ can contain $y,u,v$.
On its Hamiltonian $(u,v)$-path, replace an internal member of
$T$ at positive distance at most four from $y$ by $x$. This
preserves both incident edges since $x$ sees all of $U$. Such
a position exists unless $t=4$ and $x,y,u,v$ are four distinct
vertices of $T$. Indeed, the $t-1$ independent positions of $T$
require $t-2$ separating positions, leaving only two extra vertices
of $U$. Thus at most three consecutive positions belong to $U$.
If any internal $T$-position differs from $y$, the nearest such
position is at distance at most four from $y$. Otherwise all
$t-1\ge3$ positions of $T$ are occupied by $u,v,y$, forcing
$t=4$ and these three vertices to be distinct.

In the exceptional case each vertex of $T$ belongs to a copy of
$S_0$ on $U$ and three members of $T$. Such a copy is
Hamiltonian-connected by the core condition for singleton sets,
so its minimum degree is at least three. Since $T$ is independent
and $|U|=4$, any two vertices of $T$ have at least two common
neighbors in $U$. We can therefore join $x$ to $u$ and $y$ to $v$
through distinct common neighbors, giving $\lambda=4$.

For $t=3$ the copy is a $W_5$ on five vertices, possibly with
extra edges, and the independent
pair consists of opposite rim vertices. Hence all edges between
$U,T$ are present. Pair coincident attachments first and then
pair across the parts whenever possible. For pairs within a part
use distinct spare vertices of the opposite part. This gives
$0\le\lambda\le4$, which satisfies~\eqref{lambda} since $m=5$
and $d_i\ge k-2$.

Between the selected ends in $F_i$, a Hamiltonian path gives a set
$A_i$ of at least $d_i$ lengths by going directly from the end of
larger degree to each of its neighbors on the path and then following
the path. For $m+p_0<\ell\le2k$ put $r=\ell-4-\lambda$. Then
\[
          p_0-1-\epsilon\le r\le d_1+d_2,\qquad
          d_1+d_2\ge p_0+1+\epsilon .
\]
The sets $A_1$ and $r-A_2$ lie in an interval of
$p_0-1+|r-p_0|<d_1+d_2$ integers, so they meet. The two resulting
paths, the four joining edges and the paths in $S$ give an
$\ell$-cycle. This completes $[3,2k]$, a contradiction.

Finally the four graphs in the statement are cores by
\cite[Appendix~A]{LTZ}, since each also contains a triangle.
\end{proof}
\subsection{Rooted paths and the triangle-free case}\label{triangles}

A \emph{diamond} is a $K_4$ with one edge deleted. We use the following
consequences of two rooted path arguments in LTZ. The qualification
on the ambient graph in the original statements merits explanation.

\begin{lem}\label{path}
Let $xy\notin E(H)$, let $H+xy$ be $2$-connected and suppose each
nonroot has degree at least $d\ge3$ in $H$. Put $L=\mathcal L_H(x,y)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $H-\{x,y\}$ is a subgraph of $G$, then $w_3(L)\ge2d-5$
unless $d=4$ and some component of $H-\{x,y\}$ is a triangle all
of whose vertices are adjacent to both roots.
\item If $H-x$ is triangle-free, then $L$ contains $d-1$ terms in
arithmetic progression with common difference two.
\item If $d\ge4$ and $H-x$ contains neither a diamond nor a
triangular prism as a subgraph, then $w_2(L)\ge2d-4$.
\end{enumerate}
\end{lem}
\begin{proof}
In the proof of~\cite[Lemma~2.45]{LTZ} the ambient graph is used
only to exclude the four graphs in Lemma~\ref{nocore}. We give
the deduction. Every nonempty subgraph $J$ of $G$ with
$\delta(J)\ge r\ge3$ has order at least $2r$. Otherwise the ends
of every edge have a common neighbor. Fix a triangle $abc$ in $J$,
and let $U$ consist of the vertices outside it with two neighbors
on it. No vertex has three, and $U$ is independent, by exclusion
of $K_4$ and $W_5$. Counting edges from the triangle and then
bounding the degree of a vertex of $U$ gives
\[
 r-2\le 3(r-2)-(|J|-3)\le |U|\le |J|-1-r\le r-2 .
\]
Equality forces the remaining $r-2$ vertices to see all of $U$
and exactly one vertex each of the triangle. Let $u\in U$ see
$a,b$. Some remaining vertex $v$ sees $c$ by degree. If another
vertex $w\in U$ sees $b,c$, the triangles $abu,cwv$ form a prism
with the edges $ac,bw,uv$. The same holds with $a,b$ interchanged.
Thus all of $U$ see $a,b$ and all remaining vertices see $c$.
The latter must span an edge by degree, so $r\ge4$. Its ends and
$a,b$ give the two disjoint edges of a $D_3^-$ opposite $c$ and
two vertices of $U$, a contradiction.

For $d=3$ use Lemma~\ref{coy}. For $d\ge4$ apply the reduction
of~\cite[Lemma~2.5]{LTZ} if $H+xy$ has a separating pair. It gives
a $3$-connected graph with two boundary vertices as roots, whose
paths off their joining edge extend by a fixed length to the required
paths. The interior is a subgraph of $G$, and its degrees counting
the roots are unchanged. For $d=4$, Lemma~\ref{root}(ii) gives
width three except for the two clique configurations. The partition
type contains $K_4$ in the interior. In the complete type a boundary
vertex other than $x,y$ would form a $K_4$ with the interior triangle.
Thus the only exception is the one stated in (i).
For $d\ge5$ let $Q$ denote the reduced graph, or $H+xy$ if no
reduction was necessary. By Lemma~\ref{root}(i) we may assume
$|Q|<2d$. Applying the order bound to the interior with $r=d-2$
gives $|Q|\ge2d-2$. If the roots had no common neighbor we could
take $r=d-1$, a contradiction. Thus length two is available and
Lemma~\ref{root}(i) gives width at least
$\min\{2d-5,|Q|-3\}=2d-5$.

For (ii) and (iii) we adapt the induction on $(d,|H|)$
in~\cite[Lemma~2.48(A),(B), pp.~45--48]{LTZ}. There $H-x$ is
assumed to be a subgraph of a counterexample to the even cycle
theorem. We show why our hypotheses suffice. Lemmas~2.46 and~2.47
of LTZ require no ambient graph, and the latter gives (ii) for $d=3$.

In the reduction at a separating pair and in each inductive step
with two old roots, retain $x$ as the first root whenever present.
In the other inductive steps take the new root first, whether it
is adjoined to a block or represents a set of attachments. The
second root is a vertex of $H-x$ with only its original edges
after the first root is deleted. In particular, a root representing
a single attachment can be identified with that attachment.
Thus deleting the first root always leaves a subgraph of $H-x$,
which inherits the required exclusions. The construction on
p.~48 of LTZ that retains $x$ opposite a new root uses only
Lemma~2.1 or~2.3 of LTZ and requires no induction.

The only further use of the ambient graph in that proof is to
exclude a triangular prism in the complete graph exception in
the first row of the table on p.~46 of LTZ. In the notation
there, $S=\{s_1,s_2\}$ and $T=\{t_1,t_2\}$ form the parts of a
$K_{2,2}$ with $T\subseteq N_H(x)$. The end block with interior
$\{u,v\}$ and attachment $c$ is a triangle outside
$R=\{x\}\cup S\cup T$. Each of $u,v$ has three neighbors in $R$.
Three neighbors in $S\cup T$ would give a diamond in $H-x$,
so each sees $x$.

For $w\in\{u,v\}$, $y$ has a neighbor outside $R\cup\{w\}$.
If $y=c$, it sees both $u,v$. If $y\ne c$, the end block
meets the rest of the component of $y$ in $H-R$ only at $c$.
Thus adding $w$ to either part preserves the required neighbor
of $y$ outside the parts. If $w$ sees all of $S$, we can enlarge
$T$. If $w$ sees all of $T$, we can either replace a nonneighbor
of $x$ in $S$ by $w$, increasing $|S\cap N_H(x)|$, or, when
$S\subseteq N_H(x)$, take $T,S\cup\{w\}$ as the new parts.
Each change contradicts the maximality conditions in LTZ.
Thus $u,v$ each see one vertex in each part. They have no common
neighbor there, since they already have the common neighbor $c$
and $H-x$ is diamond-free. Relabeling if necessary, the triangles
$us_1t_1$ and $vs_2t_2$ are joined by the matching
$uv,s_1t_2,s_2t_1$. This prism lies in $H-x$, which is impossible
under either (ii) or (iii). This proves both assertions.
\end{proof}

\begin{lem}\label{forced}
If $G$ contains a triangle, then it contains a diamond.
\end{lem}
\begin{proof}
Suppose $abc$ is a triangle and $G$ contains no diamond.
Every vertex off the triangle has at most one neighbor on it.
Take a component $F$ of $G-\{a,b,c\}$. In the graph on
$F\cup\{a,b,c\}$ identify $a,b$ to a root $x$, put $y=c$ and
delete $xy$. Denote the resulting graph by $H$. Then $H+xy$ is $2$-connected
by $3$-connectivity of $G$, and nonroot degrees are unchanged.
The graph $H-x$ is a subgraph of $G$, so it contains no diamond
by assumption and no triangular prism by Lemma~\ref{nocore}.
By Lemma~\ref{path}(iii) the path lengths have width at least
$2k-4$ with gaps at most two. Each path can be closed through
the triangle by one or two edges, whichever of $a,b$ is its
restored end. Formula~\eqref{sum} gives $2k-2$ consecutive
lengths, a contradiction.
\end{proof}

It remains in this subsection to find a triangle. Suppose $G$ is
triangle-free. Recall that $\mathcal A_j$ denotes a progression
of $j$ terms with common difference two.
A set of lengths has property $(*)$ if for each parity it contains
two lengths of that parity differing by two or four. We will use
three observations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two progressions $\mathcal A_{k-3}$ add to an
$\mathcal A_{2k-7}$, and $2k-7\ge k-1$. Thus two closing lengths
of opposite parities suffice.
\item An $\mathcal A_{k-3}$ and an $\mathcal A_3$ add to an
$\mathcal A_{k-1}$. If the latter summand is available in both
parities, choose the one giving odd sums.
\item Adding a pair of difference two or four to an
$\mathcal A_{k-2}$ gives an $\mathcal A_{k-1}$ or an
$\mathcal A_k$, respectively. Thus closing lengths satisfying
$(*)$ suffice.
\end{enumerate}
In each use the lengths of fixed connecting paths are included
before choosing the closing parity.

For a subgraph $H$ of $G$ put
$D_H=\{v\in V(G)\setminus V(H):d_H(v)=2\}$. A vertex $v\in D_H$
\emph{represents} the \emph{type} $N_H(v)$. A type \emph{occurs}
in a set if the set contains a representative of that type.
For two distinct types the lengths between
them are the lengths of paths consisting of an edge from one
representative to $H$, a path in $H$ (possibly trivial) and an
edge to the other representative. They depend only on the types.

In the next lemma let $H$ be a $2$-connected nonbipartite subgraph
of $G$ such that each vertex of $G-H$ has at most two neighbors in $H$.

\begin{lem}\label{types}
Let $F$ be a component of $G-H$. Suppose that whenever at least
two types occur in $F$, either a pair of them gives an $\mathcal A_3$
of each parity, or the types can be partitioned into two nonempty
classes such that the types in one class share a neighbor and the
lengths common to all pairs across the classes satisfy $(*)$.
Then $F$ is $2$-connected and at most one type occurs in $F$.
\end{lem}
\begin{proof}
We have $\delta(F)\ge k-2$. If $F$ has a cut vertex, take two
end blocks $B_i$ with cut vertices $c_i$ and interiors $W_i$,
$i=1,2$. Neither is a cut-edge. Each $W_i$ has at least two
neighbors in $H$, since otherwise $c_i$ and at most one other
vertex separate it from the rest of $G$. Choose edges $v_ih_i$
with $v_i\in W_i$, $h_i\in H$ and $h_1\ne h_2$. Apply
Lemma~\ref{path}(ii) to $B_i-v_ic_i$ with roots $v_i,c_i$ at
degree $k-2$. This gives an $\mathcal A_{k-3}$ in each block.
Join $c_1,c_2$ off both interiors, using a trivial path if they
coincide. Linking $h_1,h_2$ disjointly to an odd cycle in $H$
gives closing paths of opposite parities. Observation (i) gives
a contradiction.

Thus $F$ is $2$-connected. If two types give an $\mathcal A_3$
of each parity, use their representatives $u,v$ as roots in
$F-uv$. Lemma~\ref{path}(ii) at degree $k-2$ and observation (ii)
suffice. Otherwise, if several types occur, add roots $x,y$ to
$F$, each adjacent to the representatives of all types in its class.
Assign $y$ to the class with a common neighbor in $H$. Deleting
$x$ leaves a graph isomorphic to a subgraph of $G$, by replacing
$y$ by this neighbor and retaining the indicated edges. Joining
$x,y$ gives a $2$-connected graph since their neighborhoods in $F$
are nonempty and disjoint. Every nonroot now has degree at least
$k-1$. Use Lemma~\ref{path}(ii) and delete the two root edges
from each path. The lengths still give an $\mathcal A_{k-2}$,
and observation (iii) applies since the closing lengths work
for every pair across the classes.
\end{proof}

We record two ways to use this lemma. Let $F$ satisfy the hypotheses
of Lemma~\ref{types}. We say that two distinct attachments $u,v$ of
$F$ in $H$ \emph{pair} through $F$ if there are distinct vertices
$r,s\in F$ such that $ur,vs\in E(G)$. Apply Lemma~\ref{path}(ii) to $F-rs$
with roots $r,s$ and degree bound $k-2$. Appending $ur$ and $sv$
to the resulting paths gives an $\mathcal A_{k-3}$ of $(u,v)$-path
lengths.
Failure to pair means that $u,v$ have the same unique neighbor
in $F$. If $F$ has no type, every two attachments pair and we
obtain an $\mathcal A_{k-2}$, since $\delta(F)\ge k-1$.

If there is just one type and $u$ is an attachment outside it,
add a root adjacent to all representatives and use a neighbor of
$u$ in $F$ as the other root. Joining the roots gives
$2$-connectivity and the nonroot degrees are at least $k-1$.
Lemma~\ref{path}(ii) gives an $\mathcal A_{k-2}$. Delete the edge at the added root from each path and append
the edge to $u$ at the other end. If the lengths from a
representative to $u$ through $H$ satisfy $(*)$, observation (iii)
gives a contradiction.

\begin{lem}\label{hastriangle}
$G$ contains a triangle.
\end{lem}
\begin{proof}
Continue to assume $G$ is triangle-free. We follow the shortest
odd cycle and ear construction of~\cite[Lemma~2.51]{LTZ}, using
the preceding three observations for odd lengths.

\noindent\textbf{A shortest odd cycle.}
Let $C$ be any shortest odd cycle, of length $N\ge5$, with vertices
numbered modulo $N$. It is induced. If a vertex outside $C$ has two
neighbors on $C$, their even arc has length two, since a longer
even arc could be replaced by two edges to shorten the odd cycle.
This also excludes three neighbors. The possible types are therefore
$\{i-1,i+1\}$, labeled by $i$.

For two labels at cyclic distance $h\ge2$, replacing the ends of
the two arcs by representatives gives lengths $h,N-h$. Entering
instead by the other neighbor and then the original end adds two
at that end. Thus $h,h+2,N-h,N-h+2$ occur, and if $h\ge3$ we may
make both changes at once to obtain an $\mathcal A_3$ of each
parity. For adjacent labels $0,1$ the four lists of internal
vertices
\[
 (1,0),\quad(-1,0,1,2),\quad(-1,-2,\ldots,2),\quad(1,2,\ldots,N-1,0)
\]
give $3,5,N-1,N+1$, respectively, where the third list runs
backwards modulo $N$. When $N=5$, labels $0,2$ also give six
via $4,0,1,2,3$. Hence every pair gives $3,5,4,6$ and we may
separate any one label from the others. For $N\ge7$, if all
distances are at most two, the labels lie in three consecutive positions. For three
labels separate the middle one from the other two, which have a
common neighbor. For two labels take singleton classes. Thus
Lemma~\ref{types} applies.

Let $F_1,F_2$ be distinct components of $G-C$, and suppose that
$u_i,v_i$ pair through $F_i$ for $i=1,2$. We call these pairs
\emph{alternating} if the four attachments are distinct and occur
in the cyclic order $u_1,u_2,v_1,v_2$ on $C$, up to interchanging
the ends of either pair. Alternating pairs are impossible.
Indeed, in this order there are two ways to close the
paths through $F_1,F_2$ by two disjoint arcs of $C$. The two pairs
of arcs partition $E(C)$, so their total lengths have opposite
parities, contradicting observation (i).

If a component has type $i$, it sees only $i-1,i,i+1$.
For any further attachment the preceding arc calculation, replacing
just the first end, gives $(*)$ and the single-type argument applies.
All three positions occur by $3$-connectivity. The extremes pair,
since otherwise their unique common neighbor and $i$ would separate
the component's remaining vertices from $C-\{i\}$. Delete the two
extremes. By $3$-connectivity a path from $i$ to the rest of $C$
now goes through another component. If it has a type, its extremes
must be $i,i+2$ or $i,i-2$. Otherwise every two attachments pair.
Both alternatives yield alternating pairs. Thus $D_C=\emptyset$.

If one component misses a vertex of $C$, delete two successive
attachments of that component bounding a nonempty gap. Both open
arcs are nonempty, as there are at least three attachments.
A shortest path between the arcs through the remaining graph
gives an alternating pair in a different component. If every
component sees all of $C$, two components again give alternating
pairs. Hence $G-C$ is $2$-connected. In particular no outside
vertex sees any shortest odd cycle twice.

\noindent\textbf{Adding an ear.}
We may now also take $C$ to be an odd cycle two edges longer than
a shortest one, with just one chord spanning three edges, provided
$G-C$ is $2$-connected and $D_C=\emptyset$. Put $N=|C|$. In this
case replacing the three-edge arc by the chord gives a shortest
odd cycle $C'$ of length $N-2$. Each vertex outside $C$ has at
most one neighbor on $C'$ by the preceding argument. The two
vertices of $C$ omitted from $C'$ are adjacent, so triangle-freeness
allows at most one neighbor among them. Thus each vertex outside
$C$ has at most two neighbors on $C$, and $D_C=\emptyset$ reduces
this bound to one.

For either choice of $C$, an \emph{ear} is a path with distinct
ends on $C$ and a nonempty set of internal vertices, all off $C$.
Choose a shortest ear $P=v_0\ldots v_\ell$ and put
$U=\{v_1,\ldots,v_{\ell-1}\}$. Since no exterior vertex has two
neighbors on $C$, we have $\ell\ge3$. Subject to the choice of $\ell$, minimize the
length $a$ of the arc between the ends of $P$ having the same parity
as $\ell$. Number the cycle along this arc from $v_0=0$ to $v_\ell=a$.
The other arc together with $P$ forms an odd cycle, so
$N-a+\ell\ge N-2$ and hence $a\le\ell+2$. Minimality excludes any
extra edge incident with $U$ in $H=G[V(C)\cup U]$. Every vertex of
$H$ other than possibly $0,a$ has a neighbor in $G-H$ by degree.

We use the local calculation for this ear in~\cite[p.~51 and
Appendix~B]{LTZ}. It gives the following three facts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each vertex outside $H$ has at most two neighbors in $H$.
\item The types in each component of $G-H$ satisfy the hypothesis
of Lemma~\ref{types}.
\item For each type there is a vertex $u\in C-\{0,a\}$ outside the
type such that the lengths from a representative to $u$ through
$H$ satisfy $(*)$.
\end{enumerate}
For clarity, two neighbors on $P$ must be two steps apart, by
minimality and triangle-freeness. A neighbor $v_i\in U$ and one
in $C-\{0,a\}$ require $i+2,\ell-i+2\ge\ell$. Along with
$D_C=\emptyset$ this precludes three neighbors. For $\ell\ge5$
the only types left are $\{v_{i-1},v_{i+1}\}$, so the odd cycle
through $P$ gives (ii). To the nearer end, say $0$, there are
routes of lengths $i,i+2$ avoiding $a$. Appending either arc of
$C$ to an internal position gives (iii). For $\ell=3,4$ the
calculations in Appendix~B of LTZ use the lower bound
$\max\{5,N-2\}$ on the odd girth and the fact just proved about
outside neighbors of a shortest odd cycle. Their conclusions
supply both parities, as required here.

Each component of $G-H$ is therefore $2$-connected with at most
one type. One seeing all of $C-\{0,a\}$ has none by (iii) and
the single-type argument.

\noindent\textbf{Components outside the ear and cycle.}
Suppose there are several components of $G-H$. Each sees at least
two vertices of $U$, since $G-C$ is $2$-connected. In a component
seeing $C$, consider pairs with one attachment on $C$ and the
other in $U$. These pairs cover all its attachments on $C$ and
at least two in $U$. Indeed, a failure to pair requires a mixed
type $\{u,v\}$ with $u\in C$, $v\in U$ and a unique representative.
Only this pair can fail. If the only attachments are $u,v,v'$
with $v'\in U$, deleting the representative and $v'$ would
disconnect $G$.

Two disjoint such pairs from different components are impossible,
by joining the ends in $U$ along $P$ and those on $C$ by either
arc, and applying observation (i). Thus if one component gives
pairs $(s,e),(t,f)$ with $s\ne t$ in $U$, every pair from a
second component must meet both and have its end on $C$ in
$\{e,f\}$. If a second component sees $C$, apply the same argument
to its pairs. When $e=f$ every pair of the second component
uses $e$, so two such pairs with different ends in $U$ force
every pair of the first component to use $e$ as well. If
$e\ne f$ the only possible pairs are $(s,f),(t,e)$ and both
must occur. In either case all attachments on $C$ lie in
$\{e,f\}$, whereas at least $N-2\ge3$ positions attach.
Consequently only one component sees $C$.

Choose an attachment $s\in U$ of this component and a pair $u,v$
of a second component, whose at least three attachments all lie
in $U$. Identify the ends of $P$ to form a cycle with the identified
vertex $z$. Link $s,z$ disjointly to $u,v$ on this cycle, allowing
a trivial link. Restore $z$ at the end $b$ of $P$ used by its link.
The first component has no type, so $s$ pairs with a cycle
attachment $e\ne b$. The links and either $(b,e)$-arc again give
a contradiction by observation (i). Thus $G-H$ is $2$-connected
and $D_H=\emptyset$.

\noindent\textbf{Closing the paths.}
Any two internal vertices of the three arms $P$ and the two arcs
of $C$ now pair through $G-H$ with an $\mathcal A_{k-2}$.
It suffices to obtain $(*)$ between two of them inside $H$.
Let the three arms, in order, be the chosen arc of $C$, the path
$P$ and the other arc of $C$. Their lengths are $a,\ell,d$,
respectively, where $d=N-a$. At internal positions $i,j$ on the
first two arms, measured from $0$, put $p=a-2i$ and $q=\ell-2j$.
The lengths of the two routes through a single end differ by
$|p+q|$, whereas those of the two routes using the third arm
differ by $|p-q|$. The two pairs have opposite parities since
$a\equiv\ell\pmod2$ and $a+d=N$ is odd.
For even $a,\ell$ take $(p,q)=(0,2)$. For odd $a,\ell$ with
$a\ge3$ and $\ell\ge5$ take $(p,q)=(1,3)$. If $a\ge5$ and
$\ell=3$, take $(p,q)=(3,1)$. Each choice gives $(*)$.

If $a=\ell=3$ or if $a=1$ and $\ell\ge5$, take positions $i,1$
on the last two arms with $\ell-2i=4-a$.
The lengths
\[
       i+1,\quad \ell-i+d-1,\quad i+a+d-1,\quad \ell-i+a+1
\]
give differences four and two within the parity classes.

Only $a=1,\ell=3$ remains. If $C$ is shortest, replace $01$ by
$P$ and repeat the ear argument once. The new cycle has just the
chord $01$, and its exterior is $2$-connected with no type, as
proved above. If $C$ already has a chord, write it as $h(h+3)$
modulo $N$. For $1\le h\le N-3$, go from $v_1$ through $v_2,1$
to $h$ and then to $h+1$ directly or via $h+3,h+2$. This gives
$h+2,h+4$. Going backwards from $0$, entered directly or via
$v_2,1$, gives $N-h,N-h+2$. In the remaining cases reflection
in $01$ reduces to $h=0,-1$. Enter $0$ as before and reach $2$
backwards or in two steps using the chord, giving $N-1,N+1,3,5$.
In all cases $(*)$ holds. This contradicts observation (iii)
and proves the lemma.
\end{proof}
\subsection{Closing paths through a component}\label{closings}

By Lemmas~\ref{forced} and~\ref{hastriangle}, $G$ contains a
diamond. We now derive a contradiction from its presence. The following two lemmas
adapt the contractions in~\cite[pp.~52--53]{LTZ}. Let $S$ be a
vertex set with $|S|\ge3$ and $F$ a component of $G-S$.

\begin{lem}\label{two}
Let $S_1,S_2$ be disjoint subsets of $S$, each seen by $F$, and
suppose at most one neighbor of $F$ in $S$ is outside their union.
Replace $S_1,S_2$ by two roots, joining each root to the vertices
of $F$ seeing the corresponding set, and omit the rest of $S$.
If no vertex of $F$ loses more than $\ell\in\{0,1\}$ neighbors,
there is no interval $[b,b+2\ell+2]$ of path lengths in $G[S]$
available between every pair of vertices across $S_1,S_2$.
\end{lem}
\begin{proof}
Adding the edge between the roots gives a $2$-connected graph.
Indeed, after deleting a vertex of $F$, each remaining component
has a neighbor in at least one of the sets by $3$-connectivity
of $G$. Deleting a root leaves the other joined to $F$.
Apply Lemma~\ref{path}(i) at degree $k-\ell\ge5$. After restoring
the roots, the asserted interval would close the paths to give
$2(k-\ell)-5+2\ell+3=2k-2$ consecutive lengths.
\end{proof}

For a nonempty proper subset $A$ of $S$, put $Y=S\setminus A$.
For $j\in Y$ and $v\in V(G)\setminus S$ define
\[
 L_j=\bigcap_{a\in A}\mathcal L_{G[S]}(a,j),\qquad
 m(v)=d_Y(v)+\max\{0,d_A(v)-1\}.
\]
We write $m$ for $m(v)$ when the vertex is clear.
\begin{lem}\label{one}
Suppose that $F$ sees both $A$ and $Y$, and $d_A(v)\le2$ for
$v\in F$. It is impossible to choose $b_m\in\{1,2,3\}$ for each
positive value $m$ of $m(v)$ so that
\begin{equation}\label{interval}
             [b_m,b_m+2m]\subseteq
                     \bigcup_{j\in N_Y(v)}L_j
             \qquad\text{whenever }m=m(v)>0.
\end{equation}
For $m=1$ the condition may be omitted if each $L_j$ contains
five consecutive integers, allowing one exceptional $j$ when
$|A|=1$.
\end{lem}
\begin{proof}
Suppose the choice is possible. Identify $A$ to a single vertex
$\alpha$ in $G[A\cup F]$ and discard loops and duplicate edges.
The degree loss at $v\in F$ is $m(v)$. If the resulting graph is
a single block, let $B$ be that block and put $c=\alpha$.
Otherwise choose an end block $B$ with cut vertex $c$ such that
$\alpha\notin B-c$. Put $W=B-c$. When $c=\alpha$ we have
$W=F$ since $F$ is connected. Otherwise the only neighbors of
$W$ outside $B$ lie in $Y$ in the original graph. Thus $W$ sees
$Y$, in at least two vertices if $c\ne\alpha$ or $|A|=1$, by
$3$-connectivity. Put $M=\max_{v\in W}m(v)\ge1$.

Extend a path from $v\in W$ to $c$ by a fixed path of length $p$
from $c$ to $\alpha$ avoiding $W$. For each $j\in N_Y(v)$,
restoring $\alpha$ and using the edge $jv$ allows us to add
$p+1+L_j$ to its length. If~\eqref{interval} holds at $M$, then
for each maximizer we may
add $p+1+[b_M,b_M+2M]$, choosing $j$ for each length separately.
For $M\ge k-1$ one path already suffices. Otherwise $d_B\ge k-M\ge2$
on $W$, so $B$ is $2$-connected.

If $M=1$ and~\eqref{interval} was omitted, choose $v\in W$
and $j\in N_Y(v)$ with five consecutive lengths in $L_j$.
Such a choice exists by the preceding attachment count.
Lemma~\ref{path}(i) in $B-vc$ gives $2(k-1)-5+5=2k-2$
consecutive cycle lengths. In the remaining case add a root $z$
adjacent to the maximizers in $W$ and take $c$ as the other root.
Joining $z,c$ gives $2$-connectivity, and all nonroots have degree
at least $k-M+1$. Delete the first edge of each path obtained
from Lemma~\ref{path}(i). By~\eqref{interval} this gives
\[
                    2(k-M+1)-5+2M+1=2k-2
\]
consecutive lengths unless $M=k-3$ and $W$ is a triangle complete
to $z,c$. Here $W$ is connected since $B$ is $2$-connected.

In that exception $c=\alpha$, since otherwise $G[W\cup\{c\}]$
is a $K_4$. Hence $W=F$, $p=0$ and all its vertices attain $M$.
Paths to $\alpha$ of lengths $1,2,3$ give the interval
$[b_M+2,b_M+2k-2]$. For $b_M=1,3$ this contains $k-1$ consecutive
odd terms. For $b_M=2$ its odd terms are $5,7,\ldots,2k-1$, and
$W$ gives length three. This too is impossible.
\end{proof}

\subsection{A complete bipartite subgraph next to an edge}\label{complete}

\begin{prop}\label{forbid}
Let $xy$ be an edge, $X=\{x,y\}$, and let $G-X$ contain a
$K_{p,q}$ with parts $Z,B$ of orders $p,q$, respectively. Put
$T=B\cap N(x)\cap N(y)$. Neither of the following is possible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $q\ge3$, $|T|\ge3$ and either $p\ge q-1$ or both $p=q-2$
and $T=B$.
\item $q\ge4$, $p\ge q-1$ and $|T|\ge2$.
\end{enumerate}
\end{prop}
\begin{proof}
We adapt~\cite[Proposition~2.52]{LTZ}. Treat (i) first and then
(ii), maximizing $(q,|T|,p)$ lexicographically in the case under
consideration. Thus $|T|=2$ in (ii). Put $S=X\cup Z\cup B$,
$B_0=B\setminus T$.

The edge $xy$ gives the useful bound
\begin{equation}\label{qbound}
               q\le k-2\ \text{ if }p\ge q-1,\qquad
               q\le k-1\ \text{ if }p=q-2.
\end{equation}
Indeed, for $1\le h\le\min\{q,p+1\}$ take an $(x,y)$-path
alternating through $h$ vertices of $B$ and $h-1$ vertices of
$Z$, with its first and last internal vertices in $T$. For $h=1$
use one member of $T$, and otherwise use two distinct members.
Adding $xy$ gives length $2h+1$. We must have
$\min\{q,p+1\}\le k-2$.

We give the local neighborhood bounds used below. There is no
edge from $Z$ to $X$, by exclusion of $W_5$. An edge inside $Z$
gives a $D_3^-$ in (i) or configuration (i) in (ii). If $p=q-2$,
enlarge $B=T$ to all common neighbors of $X\cup Z$, retaining $q$
for the original order of $B$ and updating $S$. For a vertex
$v$ outside $S$ write $(i,r,j,t)=(d_X(v),d_Z(v),d_B(v),d_T(v))$.
As in~\cite[pp.~53--54]{LTZ}, maximality gives $r,j\le q-1$.
Indeed, if $r\ge q$, retain $q$ neighbors of $v$ in $Z$ and
add $v$ to $B$. This increases $q$ by one while preserving
$p\ge q-1$ for the new parameters, contrary to maximality. If $j\ge q$, take
$q$ neighbors of $v$ in $B$ as the new part $B$ and add $v$ to
$Z$. When $p\ge q-1$ this keeps the original $B$. When $p=q-2$
the chosen vertices of the enlarged $B$ are all common neighbors
of $x,y$, so $|T|=q$ is preserved. In either case $q$ and $|T|$
are unchanged and $p$ increases, a contradiction. Also
$\min\{r,j\}\le1$, since otherwise $v$ is the hub of a $W_5$.
In (i) we have
\[
 \begin{aligned}
 i=2&\ \Longrightarrow\ t=0,\ r\le q-2,\\
 t\ge2&\ \Longrightarrow\ i=r=0,\\
 j>0&\ \Longrightarrow\ r\le1 .
 \end{aligned}
\]
For the first assertion, suppose $i=2$. Then $t=0$ since $K_4$
is excluded. If $r=q-1$, retain just the $q-1$ neighbors of $v$
in $Z$. If $B_0\ne\emptyset$, replace a member of $B_0$ by $v$.
This keeps $q$ fixed and increases $|T|$. If $B_0=\emptyset$,
add $v$ to $B$. The new parameters satisfy $q'=q+1$,
$p'=q-1=q'-2$ and $T'=B'$. In either case we still have (i),
contrary to the maximality of $(q,|T|,p)$. Hence $r\le q-2$.
The second assertion follows from
exclusion of $W_5,D_3^-$. For the last assertion, a vertex seeing
two vertices of $Z$ and one of $T$ or $B_0$ gives, respectively,
the graph $F_8$ or $F_{10}$ of~\cite[Appendix~A]{LTZ}.
To define these graphs, start with a $K_{2,3}$ for $F_8$ or a
$K_{3,4}$ for $F_{10}$, with parts in $Z$ and $B$, respectively.
In each case take three vertices of the second part in $T$ and
join both ends of a new edge $xy$ to all three. For $F_{10}$ take
the fourth vertex of the second part in $B_0$. Add a vertex adjacent
to two vertices of the first part and to one of the three selected
vertices for $F_8$ or to the fourth vertex for $F_{10}$.
Both graphs are cores by the path calculations in that appendix
and the triangle on $xy$. In (ii), if $i=2$, then $t=0$ by
exclusion of $K_4$. If also $r>0$, a neighbor of $v$ in $Z$
together with the opposite part $T\cup\{v\}$ gives (i) with
$p'=1$ and $q'=3$. Thus $i=2$ implies $r=t=0$. If $rj>0$, then
$\max\{r,j\}\le2$, since otherwise there is a $K_{3,3}$ with an
edge in one part, excluded by (i).

\noindent\textbf{Case 1.} $p\ge q-1$.
Take $A=X$, $Y=Z\cup B$. The bounds above give
$m=r+j+\max\{0,i-1\}\le q-1$. In (i) use $j\le q-3+t$
when $r\le1$. By~\eqref{qbound} we have $d_S(x)\le q+1<k$,
so some component sees $X$ and hence also $Y$ by $3$-connectivity.
Alternation gives $[2,2q]$ in $L_z$ for $z\in T\cup Z$ and
$[3,2q]$ for $z\in B_0$. Start from $x$ with $xa$ or $xya$
for $a\in T$ and alternate in $B,Z$. For length $2q$ ending
in $Z$ start with $xayb$, $b\in T\setminus\{a\}$. Interchange
$x,y$ for the other start. For $q=3$ we are in (i), so $T=B$
and every $L_z$ with $z\in Y$ contains $[2,6]$. For $q\ge4$,
even $[3,2q]$ contains at least five consecutive integers.
Thus in Lemma~\ref{one} we may omit the condition for $m=1$.
Take $b_m=3$
for $2\le m<q-1$ and put $b_{q-1}=2$. By that lemma,
\eqref{interval} must fail at some vertex $w$. The available
lengths show that $m(w)=q-1$ and $N_Y(w)\subseteq B_0$. Hence
\[
 q-1=m(w)=d_{B_0}(w)+\max\{0,d_X(w)-1\}
 \le |B_0|+1=q-|T|+1\le q-1.
\]
Equality throughout forces $|T|=2$, $d_X(w)=2$ and
$d_{B_0}(w)=|B_0|$. Thus we are in (ii) and $N_S(w)=X\cup B_0$.
In particular, $d_S(w)=q<k$ and $|B_0|=q-2\ge2$ since $q\ge4$.

Add $w$ to $S$, taking $A=\{w\}$ and the old $S$ as $Y$. Since
$w$ has degree $q$ in the enlarged set, some component of $G-S$
sees $A$ and hence also $Y$ by $3$-connectivity.
Now $m=i+r+j\le q$, with equality requiring $i>0$.
From $w$ we have lengths $[3,2q+1]$ to all of $Y$ and $1,2$
to $X$. For these paths prepend $wx$ to the preceding alternating
paths, or use $wd$ for $d\in B_0$ followed by reversed paths
from $d$ to $X$. For length three to $X$ or $B_0$ use $wyax$
or $wdzd'$ with $d'\in B_0\setminus\{d\}$ and $z\in Z$.
Thus $b_q=1$ and $b_m=3$ for $m<q$ contradict Lemma~\ref{one}.

\noindent\textbf{Case 2.} $p=q-2$.
Here $B=T$ is the enlarged set. It is independent by exclusion
of $K_4$. Every outside vertex has $d_S\le q-1$. Indeed
$i+r\le q-1$ by enlargement, and if $j>0$ then either $i+r=0$
or $j=i+r=1$. In particular, seeing $x,z,a$ with $z\in Z$,
$a\in B$ gives a prism on $xyb$ and the triangle formed by the
outside vertex with $z,a$, where $b\in B\setminus\{a\}$.

With $A=X$ we have lengths $[1,2q-1]$ to $B$ and $[2,2q-2]$
to $Z$ by alternation. For $q\ge4$ omit $m=1$ and use
$b_{q-1}=1$, $b_m=2$ otherwise. Equality $m=q-1$ requires a
neighbor in $B$. Lemma~\ref{one} therefore implies that $X$ has
no outside neighbor. Take instead any two members of $B$ as $A$.
Both have degree $q<k$ in $S$ by~\eqref{qbound}. A vertex with
$m=q-1$ must see $q-1$ vertices in $B\setminus A$, implying
$|B|\ge q+1$. In this case alternating paths through $X\cup Z$,
with the option of using $xy$, give $[2,2q]$ to those vertices.
For smaller $m\ge2$ the same construction gives $[3,2m+3]$
to each vertex of $Y$. Each $L_z$ with $z\in Y$ contains five consecutive
integers. Using $b_{q-1}=2$, $b_m=3$ otherwise and omitting $m=1$
contradicts Lemma~\ref{one}.

Finally let $q=3$, $Z=\{z\}$. With $A=X$, use $b_1=2,b_2=1$.
Thus either $X$ has no outside neighbor or some outside vertex
$w$ sees both $x,y$. No component sees both $X$ and $B$, by
Lemma~\ref{two} with $z$ omitted, loss at most one and lengths
$[1,5]$. A component seeing $B$ exists by degree. Separate one
of its attachments in $B$ from the others, again omitting $z$
with loss at most one. If $|B|\ge4$ the lengths $[2,6]$ are
available between any two of these attachments. Suppose $|B|=3$
and $w$ exists. Then $w$ lies in a different component. Adjoin $w$
to $S$. For any two attachments $b,b'\in B$, let $b''$ be the
third member of $B$. Replacing $xy$ by $xwy$ in the path
$bxyb''zb'$ of length five gives a path of length six.
Lemma~\ref{two}
leaves only $|B|=3$ with $X$ missing the exterior. Then
$d_G(x)\le4$, a contradiction.
\end{proof}

\subsection{Excluding diamonds and completing the proof}\label{finish}

Fix an edge $xy$, put $X=\{x,y\}$ and $Z_0=N(x)\cap N(y)$.
For $a,b\in Z_0$, $a\ne b$, put $U=(N(a)\cap N(b))\setminus X$.
The set $Z_0$ is independent since $K_4$ is excluded, and $U$
misses $X$ since $W_5$ is excluded. We call a $K_{3,3}$ with one
edge added in a part an \emph{augmented} $K_{3,3}$.
Proposition~\ref{forbid}(i) excludes this graph. It also shows
that every vertex outside $X\cup Z_0$ sees at most two members
of $Z_0$.

We describe the finite path calculations used in this last step.
We retain the graph names of~\cite[pp.~55--56]{LTZ}. Let $H_0$
be the diamond on $x,y,a,b$ with central edge $xy$. In the next
table first construct $H_1,\ldots,H_5$ on the left and then
$J_1,\ldots,J_7$ on the right. In each row adjoin the indicated
edges and their ends to the base graph. All occurrences are as
subgraphs, so additional edges are allowed.
\[
\begin{array}{ccl@{\qquad}ccl}
 &\text{Base}&\text{Added edges}&&\text{Base}&\text{Added edges}\\ \hline
 H_1&H_0&az,bz,aw,bw,zw &J_1&H_2&av\\
 H_2&H_0&az,bz,aw,bw,zv,vw &J_2&H_2&uv,uz,uw\\
 H_3&H_0&az,bz,xc,yc,rx,rc,rz &J_3&H_2&uv,ua,uz\\
 H_4&H_0&az,bz,av,vz &J_4&H_2&uv,ux,uy\\
 H_5&H_4&uv,uz &J_5&H_3&uc,ur\\
 &&&J_6&H_5&tb,tu,tz\\
 &&&J_7&H_5&tb,tu,tv
\end{array}
\]

In each row of the following table put $S=V(H)$ and $Y=S\setminus A$.
Strings of letters in the columns $A$ and Failures denote sets of
vertices. In addition to $K_4,W_5$, the triangular prism and the
augmented $K_{3,3}$, exclude the graphs in the column $\mathcal F$.
Here $D$ denotes an edge with three common neighbors. The column
$d$ gives an upper bound on $\min_{a\in A}d_S(a)$. The entries of
$\beta$ give the successive choices $b_1,b_2,\ldots$ in~\eqref{interval},
with an asterisk marking an omitted test. For example, $*31$
means that the test for $m=1$ is omitted and
$b_2=3$, $b_3=1$.

\begin{samepage}
We \emph{retain} a nonempty set $N\subseteq S$ if adjoining to $H$
a new vertex with neighborhood $N$ creates none of the excluded
graphs. Let $n_j$ be the number of retained sets of size $j$.
If a vertex $i$ outside $S$ fails the test
in~\eqref{interval}, then $N_S(i)$ contains a set in the last
column. A dash means that no failure is possible. We give the
necessary rows of~\cite[p.~55]{LTZ} for $k\ge6$.
\[
\begin{array}{c|c|l|c|c|c|l}
 H&A&\mathcal F&d&\beta&(n_2,n_3,n_4)&\text{Failures}\\ \hline
 H_1&a&\emptyset&4&*1&(15,0,0)&-\\
 J_1&xy&H_1&3&*2&(21,9,0)&-\\
 J_2&u&H_1,J_1&4&*31&(28,24,1)&-\\
 J_3&u&H_1,J_1,J_2&3&*31&(28,25,1)&-\\
 J_4&u&H_1,J_1,J_2&3&*31&(28,31,10)&-\\
 J_5&u&H_1&3&*31&(28,25,4)&-\\
 H_3&cr&H_1,J_5&3&32&(20,8,0)&-\\
 H_2&xy&H_1,J_1,J_2,J_3,J_4&3&32&(21,11,0)&xy,\ abv\\ \hline
 H_4&xy&D,H_1,H_2&3&31&(14,5,0)&vz\\
 H_5&xy&D,H_1,H_2&3&32&(19,12,0)&buz,\ buv\\
 J_6&xy&D,H_1,H_2&3&321&(24,14,0)&-\\
 J_7&xy&D,H_1,H_2&3&321&(25,17,2)&-
\end{array}
\]
\end{samepage}

Here are details for verifying the table. For $d$ try each
missing edge incident with $A$ and discard any addition creating
an excluded graph. The possible single additions are $ux,uy$ in
$J_2,H_5,J_6,J_7$, $uz$ in $J_5$ and $vx,vy$ in $H_2$.
The two edges in any pair cannot both be added. They give the
augmented $K_{3,3}$ in $J_2,H_2$ or $D$ in $H_5,J_6,J_7$.
For paths in each induced subgraph $Q$ of $H$ use
\[
 \mathcal L_Q(s,s)=\{0\},\qquad
 \mathcal L_Q(s,t)=
 \bigcup_{w\in N_Q(s)}\bigl(1+\mathcal L_{Q-s}(w,t)\bigr)
                    \quad(s\ne t).
\]
This recurrence partitions paths by their first edge. Compute
the intersections over $s\in A$ in $H$ to obtain subsets of
$L_t$. In the starred rows they contain five consecutive lengths
except possibly at $b$ in $H_1$ and $v,z,v$ in $J_2,J_3,J_4$,
respectively.

To test whether a nonempty set $N\subseteq S$ is retained, adjoin
the new vertex and assign the vertices of each forbidden
graph in decreasing degree order, trying every unused vertex
adjacent to the images of all previously assigned neighbors.
A complete assignment is exactly a subgraph embedding.
In each row $n_5=0$. Larger sets cannot survive since retention is
inherited by subsets.
For every retained $N$ form
$m=|N\cap Y|+\max\{0,|N\cap A|-1\}$. Skip $m=0$ and the starred
entries. Record a failure if $\beta$ has fewer than $m$ entries
or the interval in~\eqref{interval} is absent from the union for
$j\in N\cap Y$ of the computed intersections. Keep the
inclusion-minimal failures. For example, in $H_4$ the intersections
for $a,b$ are $[1,5]$ and those for $v,z$ are $[2,5]$. The sets
$xy,abz,abv$ are excluded by $D,H_1,H_2$, respectively, leaving
only $vz$ as a minimal failure.

In each row $d<k$, so a component of $G-S$ sees $A$.
It sees $Y$ as well, since $|A|\le2$ and $G$ is $3$-connected.
Consequently Lemma~\ref{one} and the first seven rows exclude
$H_1,J_1,\ldots,J_5,H_3$, in that order.

\begin{lem}\label{noh2}
$G$ contains no $H_2$.
\end{lem}
\begin{proof}
Suppose $H_2$ occurs. Enlarge $\{z,w\}$ to $Z=N(v)\cap U$ and
take $A=X$, $Y=\{a,b,v\}\cup Z$ and $S=A\cup Y$. Each outside vertex $i$ sees
at most two members of $Z$ by Proposition~\ref{forbid}(ii)
with the four vertices $a,b,v,i$ opposite them. Choose $z,w$
to include these neighbors. Thus the $H_2$ row applies without
changing $m(i)$. The failure $abv$ is impossible since any such
vertex would be in $Z$. The only retained neighborhood containing
$xy$ in this row is $xy$ itself. Also $Z$ misses $X$, so the
degree bound persists. Hence by Lemma~\ref{one} some component
$F$ seeing $X$ has a vertex $t$ with $N_S(t)=X$.

If $F$ sees $\{a,b\}\cup Z$, group this set against $X$ and
omit $v$. The loss is at most one, since $m(i)\le2$ and every
outside vertex seeing both $x,y$ sees only these in $S$.
Between the two sets the lengths $[2,6]$ are available by the
paths in $H_2$, choosing $z,w$ to include any prescribed member
of $Z$. This contradicts Lemma~\ref{two}. Thus $F$ attaches
precisely at $x,y,v$ by $3$-connectivity.

Adjoin $t$ to $S$ and take a component of $F-t$ seeing $v$.
It sees $X$ by $3$-connectivity. Group $X$ against $\{v\}$
and omit $t$. A loss of two would require a vertex seeing all
of $x,y,t$, giving a $K_4$. The paths
\[
       xazv,\quad xyazv,\quad xbyazv,\quad
       xybzawv,\quad xtyazbwv
\]
and those interchanging $x,y$ give $[3,7]$. Lemma~\ref{two}
yields the contradiction.
\end{proof}

\begin{prop}\label{nodiamond}
$G$ contains no diamond.
\end{prop}
\begin{proof}
Suppose $|Z_0|\ge2$. If $U$ is empty for every pair of distinct
vertices in $Z_0$, every vertex outside $X\cup Z_0$ sees at most
one member of each set. Some component outside their union sees
$Z_0$ by degree. If it misses $X$, partition its attachments in
$Z_0$ into two nonempty sets and use the lengths $[2,4]$ between
them through $X$ and, for length four, a third attachment in
$Z_0$. Otherwise group $X$ against $Z_0$ and use $[1,3]$.
Both contradict Lemma~\ref{two} with no degree loss.

Choose $a,b$ with $U\ne\emptyset$. Suppose $c\in Z_0\setminus
\{a,b\}$. Put $A=\{a,b\}$, $Y=\{x,y,c\}\cup U$, $S=A\cup Y$.
Every outside vertex sees at most one of $A$ by definition of
$U$ and at most one of $U$ by Lemma~\ref{noh2}. No outside
vertex sees three members of $Y$. Indeed a common neighbor of
$x,y$ belongs to $Z_0$ and cannot see $c$ or a member of $U$,
the latter by Proposition~\ref{forbid}(i). A common neighbor of
$x,c,z$ for $z\in U$ gives $H_3$, and the same holds with $y$
in place of $x$. From each member of $A$ we have $[1,5]$ to $X$,
$[2,5]$ to $c$ and $\{1\}\cup[3,5]$ to $U$, by using the other
member of $A$ and a vertex of $U$ as needed. Thus $b_1=3,b_2=1$
satisfy~\eqref{interval}. By Lemma~\ref{one} no outside component
sees $A$.

Hence $|U|\ge k-2$. Now put $A=U$ and $Y=\{x,y,a,b,c\}$.
Each member of $U$ has a neighbor outside $S$, since $U$ is
independent by exclusion of $H_1$, and $|Y|=5<k$.
Take a component seeing $U$. If it misses $Y$, divide the
attachments into two nonempty sets. There is no degree loss
by exclusion of $H_2$, and between distinct $z,w\in U$ the paths
$zaxbw,zaxybw,zaxcybw$ give $[4,6]$, contrary to Lemma~\ref{two}.
If it sees $Y$, then $m\le2$ and any two neighbors in $Y$ meet
$X$, since $a,b$ miss the exterior. Using a second vertex of $U$
we have $[2,6]$ from each member of $U$ to $X$ and $[3,6]$ to
$c$. Lemma~\ref{one} with $b_1=3,b_2=2$ gives a contradiction.
Thus no edge has three common neighbors, excluding $D$.

We now have $Z_0=\{a,b\}$. Group $X$ against $\{a,b\}\cup U$.
A component seeing $X$ exists since $d_S(x)=3$ for
$S=X\cup\{a,b\}\cup U$, and it sees the other set as well.
For $z\in U$ the following paths and their images under interchange
of $x,y$ or $a,b$ give $[2,4]$ across the two sets.
\[
\begin{array}{c|ccc}
\text{Ends}&2&3&4\\ \hline
x,a&xya&xbya&xybza\\
x,z&xaz&xyaz&xbyaz
\end{array}
\]
By Lemma~\ref{two} some vertex must lose a neighbor. It cannot
see both $x,y$, both $a,b$, or two members of $U$, by the
definitions of $Z_0,U$ and Lemma~\ref{noh2}. Thus, up to
symmetry, this vertex, say $v$, sees $a$ and $z\in U$, giving $H_4$.
The $H_4$ row and Lemma~\ref{one} force a vertex $u$ outside $H_4$
seeing $v,z$, giving $H_5$. Its row in turn forces a vertex $t$
outside $H_5$ seeing $b,u,z$ or $b,u,v$. This gives $J_6$ or $J_7$, both
excluded by the last two rows and Lemma~\ref{one}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Lemma~\ref{three} a counterexample is $3$-connected.
Lemma~\ref{hastriangle} gives a triangle, and Lemma~\ref{forced}
then gives a diamond, contrary to Proposition~\ref{nodiamond}.
\end{proof}

\section{Proof of Theorem~\ref{distinct}}\label{smallproof}

We prove the assertion by induction on $k$ for $3\le k\le5$,
allowing the minimum degree to exceed $k$. Let $G$ be a
$2$-connected nonbipartite graph of order $n\ge2k-1$ and
minimum degree at least $k$.

Suppose first that $n=2k-1$. Since $\delta(G)\ge k=(n+1)/2$,
$G$ is Hamiltonian by Dirac's theorem~\cite{Dirac}. Moreover,
\[
               |E(G)|\ge\frac{nk}{2}
               =\frac{n(n+1)}{4}>\frac{n^2}{4}.
\]
Hence $G$ is pancyclic by Bondy's theorem~\cite{Bondy}. In
particular, $G$ contains cycles of all $k-1$ odd lengths
$3,5,\ldots,2k-1$.

We may therefore assume that $n\ge2k$. Under this assumption
Faudree et al.~\cite[Theorem~5]{FGJM} proved the case $k=3$.
We include this case in our proof. Suppose that the
set $L$ of odd cycle lengths of $G$ satisfies $|L|\le k-2$.
We retain the notation of Section~\ref{proofs}, but the assumption
$k\ge6$ no longer applies.

\subsection{Separating pairs and triangles}

We first show that $G$ is $3$-connected. Suppose that $\{u,v\}$
is a separating pair. As in the proof of Lemma~\ref{three}, each
side $B$ supplies an interval of $k-1$ path lengths as
in~\eqref{side}. Indeed, a bipartite side would give $k-1$ lengths
of common difference two by Lemma~\ref{coy}, and nonbipartiteness
of $G$ guarantees a $(u,v)$-path of the
opposite parity outside that side, as shown in the proof of Lemma~\ref{three}.
Together they give $k-1$ distinct odd cycle lengths. Thus every
side is nonbipartite and contains $(u,v)$-paths of both parities.
A progression of common difference two in any side is therefore
again impossible.

Adding the intervals from two sides gives $2k-3$ consecutive
cycle lengths starting at an integer at least four. At least $k-2$
of them are odd. Thus $G$ has no triangle. Choose a side $B$ with
as few vertices as possible over all separating pairs. Then
$Q=B+uv$ is $3$-connected. Indeed, $Q$ is $2$-connected and has
at least $k+1$ vertices. If $\{a,b\}$ separates $Q$, then
$\{a,b\}\ne\{u,v\}$. Since $uv$ is an edge of $Q$, some component
of $Q-\{a,b\}$ avoids both $u,v$. It is a proper subset of
$B-\{u,v\}$ since at least one of $a,b$ belongs to $B-\{u,v\}$.
It is also a component of $G-\{a,b\}$, giving a smaller side.

Both exceptions in Lemma~\ref{root}(ii) give a triangle in $B$,
even when $k=3$. Hence $w_3(\mathcal L_B(u,v))\ge k-1$.
For $k\ge4$, adding the interval from another side gives at least
$2k-2$ consecutive cycle lengths by~\eqref{sum}. For $k=3$ take
two lengths in $B$ differing by at least two. Adding the two
consecutive lengths from another side to each gives two disjoint
pairs of consecutive integers. In either case $|L|\ge k-1$, a
contradiction. This proves $3$-connectivity.

\medskip
\noindent\textbf{Triangles.}
Suppose next that $G$ contains a triangle. By the theorem of Voss
and Zuluaga~\cite{VZ} (see also~\cite[Theorem~2]{FGJM}),
$G$ has an odd cycle of length at least $2k-1$. This settles
$k=3$. If $5\in L$, it also settles $k=4$. For $k=5$, if
$3,5,7\in L$, the long odd cycle gives a fourth length. If
$3,5\in L$ but $7\notin L$, the theorem of Gao, Huo and
Ma~\cite[Theorem~4.1]{GHM} gives five consecutive cycle lengths,
since $G$ contains a triangle and $|G|\ge 7$. Their least term
must be at least eight, so they give two more odd lengths.
We may therefore assume that $k\in\{4,5\}$ and that $G$ has
no $5$-cycle.

Let $S\subseteq V(G)$ and let $F$ be a component of $G-S$ with
at least two attachments in $S$. Suppose that every vertex of $F$
has at most one neighbor in $S$. Partition the attachments into two
nonempty sets.
Adjoin to $F$ two roots $p,q$, joining each to the vertices of
$F$ seeing its set. Call the resulting graph $H$. Then $H+pq$
is $2$-connected. Deleting a root leaves the other attached to
$F$, and after deleting any vertex of $F$ each remaining component
of $F$ still sees $S$ by $2$-connectivity of $G$. Nonroot degrees
are unchanged. Lemma~\ref{coy} gives $k-1$ path lengths of
common difference one or two, all at least three since the roots
have no common neighbor. Restoring the two attachment edges gives
paths of these lengths with ends in different sets and interiors
in $F$.

Suppose first that some edge $xy$ has at least two common neighbors.
Put $X=\{x,y\}$, $Z=N_G(x)\cap N_G(y)$ and $S=X\cup Z$.
No vertex outside $S$ sees both $x,y$. Any other two vertices
of $S$ are joined in $S$ by a path of length three, as witnessed
by $zxyw$ and $xwyz$ for distinct $z,w\in Z$, and by symmetry.
Thus no outside vertex sees two vertices of $S$. Also $G[Z]$
has maximum degree at most one, since a path on three vertices
in $Z$ together with $x,y$ gives a $5$-cycle. Each $z\in Z$
therefore has degree at most three in $G[S]$. Take a component
$F$ of $G-S$ seeing $Z$.

If $F$ sees $X$, group its attachments according to $X$ and $Z$.
Between any two ends in different groups we have lengths $1,2,3$
in $S$, using the other vertex of $X$ and another member of $Z$.
If $F$ misses $X$, it has at least three attachments in $Z$ by
$3$-connectivity. Split them into any two nonempty groups.
For distinct ends $z,w$ and a third member $z'$ of $Z$ the paths
$zxw,zxyw,zxz'yw$ give lengths $2,3,4$. In either case, adding
the three closing lengths to the progression above gives at least
$k+1$ consecutive cycle lengths, all at least four. These include
at least $\lfloor(k+1)/2\rfloor=k-2$ odd lengths, all different
from the length of the triangle, a contradiction.

It remains to consider a diamond-free graph. Let $S$ be the
vertex set of a triangle. Every vertex outside $S$ sees at most
one vertex of $S$, and every component $F$ of $G-S$ sees all
three. Use the same construction with one attachment in one set
and two in the other. Each path can be closed by one or two edges.
For common difference two we get $2k-2$ consecutive lengths, and
for common difference one we get $k$ consecutive lengths, all at
least four. Together with the triangle these suffice except possibly
when $k=5$ and the common difference is one.

In that case the five consecutive lengths must contain just two
odd lengths $b,b+2$. Every $\ell\in\mathcal L_H(p,q)$ gives
an odd length greater than three among $\ell+1,\ell+2$, so
\[
                   \mathcal L_H(p,q)\subseteq [b-2,b+1].
\]
On the other hand, if $H+pq$ is $3$-connected, apply
Lemma~\ref{root}(ii) directly. Otherwise use
\cite[Lemma~2.5]{LTZ} to pass to a $3$-connected side as in the
proof of Lemma~\ref{path}(i). Its nonroots lie in $F$ and retain
their degrees, and its paths off the joining edge extend to
$(p,q)$-paths in $H$ with a fixed increase in length. In both
cases the exceptions in Lemma~\ref{root}(ii) would give a $K_4$
in $F$. Hence $w_3(\mathcal L_H(p,q))\ge4$, contradicting the
displayed inclusion. We have proved that $G$ is triangle-free.

\subsection{A nonseparating induced odd cycle}

By Bondy and Vince~\cite[p.~14]{BV}, $G$ has an induced odd cycle
$C$ such that $F=G-C$ is connected. Choose such a cycle of minimum
length $N$ and number its vertices modulo $N$. We have $N\ge5$,
and every vertex of $C$ has at least $k-2$ neighbors in $F$.

For $k=4,5$ we shall prove that
\begin{equation}\label{outside}
 F\text{ is }2\text{-connected and every vertex of }F
 \text{ has at most one neighbor on }C.
\end{equation}
For $k=3$ we need only the connectivity of $F$ and proceed
directly to Subsection~\ref{lastodd}.

Let $k\in\{4,5\}$. As in Liu and Ma~\cite[Lemma~5.1]{LM}
(see also~\cite[Lemmas~6 and~7]{LZ}), each noncut vertex of $F$ has at most two neighbors on $C$.
If it has two, their set is $\{i-1,i+1\}$ for some $i$, and we
say that the vertex \emph{represents} the type labeled $i$. Indeed, if a noncut vertex $v$ has at
least two neighbors on $C$, the arcs between successive neighbors
have length at least two and some such arc has odd length.
This arc together with $v$ induces an odd cycle. Its deletion
leaves a connected graph, since $F-v$ is connected and every
remaining vertex of $C$ has a neighbor in $F-v$. By minimality
of $N$ the omitted arcs have total length at most two. Thus
there is just one omitted arc, of length two.

Recall that $\mathcal A_j$ denotes a progression of $j$ terms
with common difference two. We use the following two path facts.
Let $x,y$ be distinct roots in a graph $H$ such that $H+xy$ is
$2$-connected and $H-x$ is triangle-free. The paths in (a) and (b)
are taken in $H-xy$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the nonroots have degree at least $r\ge3$, the
$(x,y)$-path lengths contain an $\mathcal A_{r-1}$.
\item If $|H|\ge4$ and the nonroots have degree at least three
except possibly one vertex of degree two with nonadjacent
neighbors, two $(x,y)$-path lengths differ by two or four.
\end{enumerate}
Part (a) follows from Lemma~\ref{path}(ii) applied to $H-xy$,
since deleting $xy$ changes no nonroot degree and leaves $H-x$
unchanged. Part (b) is \cite[Lemma~2.46]{LTZ} with the roots
interchanged.

We adapt the end block argument of~\cite[Lemma~2.50]{LTZ}.
Recall the calculation for types on an odd cycle at the start
of the proof of Lemma~\ref{hastriangle}. It uses only the arcs
of $C$. Between representatives of any two distinct types the
paths through $C$ give an $\mathcal A_2$ of each parity.
Moreover, for any family of at least two types, either some pair
gives an $\mathcal A_3$ of each parity, or the types split into
two nonempty classes such that those in one class have a common
neighbor on $C$ and an $\mathcal A_2$ of each parity is available
for \emph{every} pair across the classes, with the same lengths.
Indeed, for $N=5$ isolate any one label and use $3,5$ and $4,6$.
For $N\ge7$,
two labels at distance at least three give the first alternative.
Otherwise the labels lie in three successive positions. For
three labels isolate the middle one and use $3,5$ and $N-1,N+1$.
For two labels the classes are singletons.

\medskip
\noindent\textbf{End blocks of $F$.}
Suppose $F$ has a cut vertex. Take two end blocks $B_1,B_2$ with
cut vertices $c_1,c_2$ and interiors $W_i=B_i-\{c_i\}$.
Every vertex in $W_i$ has degree at least $k-2$ in $B_i$, so
both blocks are $2$-connected. Each $W_i$ sees at least two
vertices of $C$ by $3$-connectivity of $G$. Fix a path from
$c_1$ to $c_2$ in $F$ avoiding both interiors, possibly a trivial
path.

If at most one type occurs in $W_i$, we can obtain an
$\mathcal A_{k-2}$ of path lengths from $c_i$ to either of two
vertices of $C$, with interiors in $W_i$. If no type occurs,
choose any edge from $v\in W_i$ to the desired vertex and append
it to the paths given by (a) in $B_i$ with roots $c_i,v$ and
$r=k-1$. If one type occurs, adjoin a root $x$ to $B_i$ adjacent
to all its representatives in $W_i$. Joining $x$ to $c_i$ gives
a $2$-connected graph, and all nonroots have degree at least
$k-1$. Apply (a) and replace the last edge to $x$ by an edge to
either member of the type. Thus if each interior has at most one
type, choose distinct ends on $C$ and join the two families of
paths by the fixed path. Closing along the arc of $C$ giving
odd length yields an $\mathcal A_{2k-5}$ of odd lengths, since
$\mathcal A_i+\mathcal A_j$ is an $\mathcal A_{i+j-1}$.
Since $2k-5\ge k-1$, this contradicts $|L|\le k-2$.

We may assume that $W_1$ has at least two types. Let $k=5$.
For any prescribed $v_i\in W_i$, part (a) with $r=3$ gives an
$\mathcal A_2$ from $v_i$ to $c_i$ in $B_i$. If $W_2$ has no
type, we obtain an $\mathcal A_3$ there instead, using $r=4$.
Choosing $v_1,v_2$ with distinct neighbors on $C$ and closing as
above gives four odd lengths. If $W_2$ has a type, choose
$v_1,v_2$ representing distinct types. The two blocks and the
fixed path give an $\mathcal A_3$ between them. Adding the
$\mathcal A_2$ of the required parity through $C$ again gives
four odd lengths.

Let $k=4$. If two types in $W_1$ give an $\mathcal A_3$ of each
parity, close any path in $B_1$ between their representatives
through $C$ to get three odd lengths. Otherwise split the types
in $W_1$ into the two classes described above. Adjoin roots $x,y$
to $B_1$, each adjacent to all representatives in $W_1$ of the
types in its class. Assign $y$ to the class with a common neighbor
on $C$. Deleting $x$ leaves a triangle-free graph, since $y$ can
be replaced by that common neighbor. Joining $x,y$ gives
$2$-connectivity, since the roots have nonempty disjoint neighbor
sets in a $2$-connected block. All nonroots have degree at least
three except possibly $c_1$, whose neighbors are nonadjacent if
it has degree two. Apply (b) and delete the first and last edges
of both paths. The resulting lengths differ by two or four.
Adding the common $\mathcal A_2$ of the required parity through
$C$ gives at least three distinct odd lengths. This proves that
$F$ has no cut vertex. Since all its vertices now have degree
at least $k-2\ge2$ in $F$, it is $2$-connected.

\medskip
\noindent\textbf{Eliminating the types.}
Suppose two types in $F$ give an $\mathcal A_3$ of each parity.
For $k=4$ use any path between their representatives in $F$.
For $k=5$ use (a) with $r=3$ to obtain an $\mathcal A_2$ between
them. In either case closing through $C$ gives $k-1$ odd lengths.
If several types occur but no such pair exists, adjoin the two
roots to $F$ as in the preceding paragraph. Now every nonroot
has degree at least $k-1$. By (a), deleting the two root edges
from each path leaves an $\mathcal A_{k-2}$ between representatives
in different classes. Adding their common $\mathcal A_2$ of the
required parity gives $k-1$ odd lengths.

Finally, suppose the only type is $\{i-1,i+1\}$. Choose a vertex
$j$ of $C$ outside $\{i-1,i,i+1\}$ and a neighbor $v$ of $j$ in
$F$. Adjoin a root $x$ to $F$ adjacent to all representatives
of this type. Since $v$ is not a representative, adding $xv$
gives $2$-connectivity. Apply (a) with roots $x,v$ and $r=k-1$.
Delete the edge at $x$ and append $vj$ to obtain an
$\mathcal A_{k-2}$ from representatives to $j$. If the two
$(i,j)$-arcs have lengths $h,N-h$, then $h,N-h\ge2$.
Replacing $i$ by a representative gives closing lengths $h,N-h$.
Entering instead by the other neighbor of $i$ and continuing
through $i$ gives $h+2,N-h+2$. Hence an $\mathcal A_2$ of either
parity is available, again a contradiction. This proves~\eqref{outside}.

\subsection{Counting the odd lengths}\label{lastodd}

We again allow $k=3,4,5$. For distinct $u,v\in V(C)$ take
arbitrary $r\in N_F(u)$ and $s\in N_F(v)$. For $k=3$ take any
$(r,s)$-path in $F$, using the trivial path if $r=s$. For $k=4,5$, condition~\eqref{outside} gives
$r\ne s$ and $\delta(F)\ge k-1$. Part (a) of the preceding
subsection with degree bound $k-1$ gives an $\mathcal A_{k-2}$
of $(r,s)$-path lengths in $F$. Thus in all three cases, appending
$ur,sv$ and closing along the arc of $C$ giving odd length yields
$k-2$ consecutive odd lengths. They exhaust $L$. In particular
each such progression contains $N$, and, writing $M=\max L$,
we have
\begin{equation}\label{spread}
                       M-N\le 2(k-3).
\end{equation}

Suppose $F$ is bipartite. For consecutive vertices $u,v$ of $C$,
if $r,s$ are in opposite parts, every $(r,s)$-path in $F$ has
odd length. Closing with $ur,sv$ and the arc of length $N-1$
then gives $k-2$ odd lengths all greater than $N$, a contradiction.
Hence all neighbors in $F$ of vertices of $C$ lie in the same
part. Now take $u,v$ at distance two on $C$. If $r\ne s$, each
$(r,s)$-path has even length at least two. Closing with $ur,sv$
and the arc of length $N-2$ again gives $k-2$ odd lengths greater
than $N$. Consequently any two vertices at distance two on $C$
have the same unique neighbor in $F$. Since $N$ is odd, stepping
by two visits all vertices of $C$. Their common neighbor forms
a triangle with two consecutive vertices, a contradiction.

Thus $F$ is nonbipartite. We claim that $F$ contains a cycle $D$
of length $M$. For $k=3$ this follows from $|L|=1$. For $k=4,5$,
$F$ is $2$-connected by~\eqref{outside} and has minimum degree at
least $k-1$. The ends of any edge of $F$ have disjoint neighborhoods
since $F$ is triangle-free, so $|F|\ge2(k-1)$. Induction gives at
least $k-2$ distinct odd cycle lengths in $F$. They all belong to
$L$, proving the claim.

By $2$-connectivity, there are two disjoint paths from $C$ to
$D$ meeting the cycles only at their ends. Let $t$ be the sum
of their lengths. The ends divide $C$ into two arcs and $D$
into two arcs. Each arc of $C$ combines with the two paths and
exactly one arc of $D$ to give an odd cycle. Since the two arcs
of $C$ have opposite parities, the two choices use different
arcs of $D$. The two odd cycle lengths therefore have average
\[
             \frac{N+M}{2}+t
             \ \ge\ M-(k-3)+2=M+5-k,
\]
by~\eqref{spread} and $t\ge2$. Neither length exceeds $M$.
This proves the cases $k=3,4$ and forces equality throughout for
$k=5$. In particular $N=M-4$, and for \emph{every} such pair
of paths we have $t=2$ and both odd cycles have length $M$.

Fix consecutive vertices $u,v$ of $C$ and fix $r\in N_F(u)$.
For any $s\in N_F(v)$ we have $s\ne r$. Since $F$ is $2$-connected,
Menger's theorem gives disjoint paths in $F$ from $r,s$ to distinct
vertices of $D$, meeting $D$ only at their ends. Trivial paths are
allowed. Prepending $ur,vs$ gives two paths from $C$ to $D$.
As $t=2$, both paths in $F$ are trivial, so $r,s\in D$.
The arc of $D$ used with the arc of $C$ of length $N-1$ has length
\[
                         M-(N-1)-2=3.
\]
There are at most two choices for $s$, one in each direction
from $r$ on $D$. This contradicts $d_F(v)\ge k-2=3$ and proves
Theorem~\ref{distinct}.\hfill$\square$

\section*{\normalsize Declaration of AI Use}

ChatGPT 6.3 Astra Pro was used to assist in developing and checking the proofs.
The author wrote the paper and takes full responsibility for its content.

\end{document}